\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,microtype}
\usepackage{authblk}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\begin{document}
	\title{An Ore-type condition for long Berge cycles
		\thanks{ Leilei Zhang’s work was supported by  the National Natural Science Foundation of China (Grant Nos. 12601664, 12571365), JSPS KAKENHI (Grant No.~25KF0036), the Hubei Provincial Natural Science Foundation of China (Grant No.~2025AFB309), the China Postdoctoral Science Foundation (Grant No.~2025M773113), the Fundamental Research Funds for the Central Universities, Central China Normal University (Grant No.~CCNU24XJ026).}}

	\author[1]{Leilei Zhang\footnote{Email: \texttt{mathdzhang@163.com.}}}

	\affil[1]{\small School of Mathematics and Statistics, Key Laboratory of Nonlinear Analysis \& Applications (Ministry of Education), Central China Normal University, Wuhan, China}
	
	\date{}
	\maketitle
	\vspace{-2.71828em}

	\begin{abstract}
		
		Let $H$ be a $2$-connected $r$-uniform hypergraph with $n>2k$ vertices and $m$ edges, where $r,k\ge3$.
		For $k\ge r+1$, we prove that $H$ contains a Berge cycle of length at least $2k$ if every two distinct vertices
		have degree sum at least $2\binom{k-1}{r-1}+1$. This degree-sum bound is sharp for every order $n>2k$.
		
		For $3\le k\le r$, we prove that degree sum at least $2k-1$ for every two distinct vertices guarantees a
		Berge cycle of length at least $\min\{2k,m\}$, and at least $2k$ if $n\ge2r$. For each pair $(r,k)$ in this
		range with $r\ge3k-6$, the degree-sum bound is sharp at $n=3r+1$.
		
	\end{abstract}
	
	
	\section{Introduction}
	
	For a graph $G$, let $c(G)$ be the length of a longest cycle and let $\delta(G)$ be the minimum degree. Dirac~\cite{Dirac} proved that
	$c(G)\ge\min\{2\delta(G),n\}$ for every $2$-connected graph $G$ of order $n$. Ore~\cite{Ore} proved that a
	graph of order $n\ge3$ has a Hamilton cycle if every pair of nonadjacent vertices has degree sum at least $n$.
	Bondy~\cite{Bondy}, Bermond~\cite{Bermond}, and Linial~\cite{Linial} obtained the long-cycle form. If $G$ is
	$2$-connected and every pair of nonadjacent vertices has degree sum at least $a$, then $c(G)\ge\min\{a,n\}$.
	Bondy~\cite{Bondy} also proved that $c(G)\ge\min\{2k,n\}$ if all but at most one vertex of a $2$-connected
	graph have degree at least $k$. Ning and Yuan~\cite{NY} proved a stability theorem under this last degree
	condition.
	
	All hypergraphs in this paper are finite and simple. An $r$-graph is an $r$-uniform hypergraph. Its incidence
	graph $I_H$ has parts $V(H)$ and $E(H)$, with a vertex adjacent to an edge if the edge contains the vertex. We call
	$H$ $2$-connected if $I_H$ is $2$-connected. A Berge cycle of length $c$ is an alternating
	sequence $v_1,e_1,v_2,\ldots,v_c,e_c,v_1$ of distinct vertices and distinct edges with
	$\{v_i,v_{i+1}\}\subseteq e_i$ for every $i$, where $v_{c+1}=v_1$. A Berge path of length $\ell$ is a sequence
	$u_1,f_1,u_2,\ldots,f_\ell,u_{\ell+1}$ of distinct vertices and distinct edges with $\{u_i,u_{i+1}\}\subseteq f_i$
	for $1\le i\le\ell$. The vertices and edges in either sequence are its defining vertices and edges. For two defining vertices $u,v$ of a path $P$, let $P[u,v]$ denote the segment from $u$ to $v$, read in either direction. In particular, $P[u,u]$ has one vertex and no edge. We use
	$V(P)$ and $E(P)$ for these sets when $P$ is a path or a cycle. Let $c(H)$ denote the length of a longest
	Berge cycle. A Hamilton Berge cycle has all vertices of $H$ as defining vertices. For a vertex $v$, let
	$d_H(v)$ count the edges containing $v$, and let $\delta(H)$ be the minimum degree. For nonnegative integers
	$a<b$, we use $\binom{a}{b}=0$.
	
	Bermond, Germa, Heydemann, and Sotteau~\cite{BGHS} proved that an $r$-graph with minimum degree at least
	$\binom{k-2}{r-1}+r-1$ has a Berge cycle of length at least $k$ for $k\ge r+1$. For Hamilton Berge cycles, let
	$t=\lfloor(n-1)/2\rfloor$. Clemens, Ehrenm\"uller, and Person~\cite{CEP} gave the sufficient condition
	$\delta(H)\ge\binom{t}{r-1}+n-1$ for $n>2r-2$. Coulson and Perarnau~\cite{CP} proved the sharp bound
	$\binom{t}{r-1}+1$ for $r=o(\sqrt n)$. Ma, Hou, and Gao~\cite{MHG} obtained
	$\binom{t}{r-1}+\lceil(n-1)/2\rceil$ for $r\ge4$ and $n\ge2r+4$.
	
	Kostochka, Luo, and McCourt~\cite[Theorem~1.7]{KLMHamilton} determined the sharp Hamilton Berge degree bound
	for all $3\le r<n$. It is $\binom{t}{r-1}+1$ if $r\le t$, and $r$ if $r\ge n/2$. They also obtained
	minimum-degree bounds for Berge cycles of length at least $k$ for all $3\le r,k\le n$. Salia~\cite{Salia}
	proved degree-sequence conditions for Hamilton Berge cycles in uniform and nonuniform hypergraphs.
	
	For $2$-connected $r$-graphs, Jackson's theorem on bipartite graphs yields $c(H)\ge\min\{2k,n,|E(H)|\}$ when
	$2\le k\le r-1$ and $\delta(H)\ge k+1$ (see \cite[Corollary~8]{KLMII}). Without a degree condition beyond
	$2$-connectivity, Kostochka, Luo, and McCourt~\cite[Proposition~8]{KLMI} proved $c(H)\ge\min\{4,|E(H)|\}$ for
	$r\ge3$. Kostochka, Luo, and McCourt~\cite[Theorem~7]{KLMI} then proved that $c(H)\ge\min\{2k,n\}$ for $n\ge
	k\ge r+2$ if $\delta(H)\ge\binom{k-1}{r-1}+1$. This bound is sharp. For $3\le k\le r+1\le n$, the same
	authors~\cite[Theorem~10]{KLMII} proved that $\delta(H)\ge k$ implies $c(H)\ge\min\{2k,n,|E(H)|\}$. They
	showed that the degree bound is sharp for $k=3$ and $k=r+1$. For $4\le k\le r$, their examples leave a choice
	between $k-1$ and $k$ for the least degree bound that works for all orders.
	
	We consider the degree sum
	\[
	\sigma_2(H)=\min_{\substack{u,v\in V(H)\\u\ne v}}\bigl(d_H(u)+d_H(v)\bigr).
	\]
	The minimum includes pairs that lie in a common edge. Zhou and Cai~\cite{ZC} used the same degree sum for
	general hypergraphs. They proved that $\sigma_2(H)\ge\max\{2n,m+2\}$ ensures a Hamilton Berge cycle in a
	hypergraph with $n\ge2$ vertices and $m$ edges, and showed that their bound is sharp. A related theorem of Li,
	Lu, and Luo~\cite[Theorem~8]{LLL} uses degrees in the $2$-shadow, the graph in which two vertices are adjacent
	if they lie in a common hyperedge. They proved that a hypergraph of order $n\ge6$ with edges of size at most
	three has a Hamilton Berge cycle if every nonadjacent pair in its $2$-shadow has degree sum at least $n+65$.
	
	Our aim is to bound the degree sum needed for a Berge cycle of length at least $2k$ in a $2$-connected
	$r$-graph. The results of Kostochka, Luo, and McCourt suggest the two thresholds in the following theorems. In
	each range, the degree-sum condition allows one vertex to have degree below the earlier minimum-degree bound.
	
	\begin{theorem}\label{thm1}
		Let $r\ge3$ and $k\ge r+1$ be integers, and let $H$ be a $2$-connected $r$-graph with $n>2k$ vertices. If
		\[
		\sigma_2(H)\ge2\binom{k-1}{r-1}+1,
		\]
		then $c(H)\ge2k$. For each such pair $(r,k)$, the degree-sum bound is sharp for every order $n>2k$.
	\end{theorem}
	
	\begin{theorem}\label{thm2}
		Let $3\le k\le r$ be integers, and let $H$ be a $2$-connected $r$-graph with $n>2k$ vertices and $m$ edges. If
		\[
		\sigma_2(H)\ge2k-1,
		\]
		then $c(H)\ge\min\{2k,m\}$. In particular, $c(H)\ge2k$ if $n\ge2r$.
		For each pair $(r,k)$ in this range with $r\ge3k-6$, the degree-sum bound is sharp at $n=3r+1$.
	\end{theorem}
	
	Section~\ref{sec:sharp} shows that the term $m$ in Theorem~\ref{thm2} cannot be omitted. It also settles
	a question from \cite[Section~8]{KLMII} for $4\le k\le r$ and $r\ge3k-6$. In this range, minimum degree $k-1$
	alone does not ensure a Berge cycle of length at least $\min\{2k,n,m\}$.
	
	We use the cycle and path methods of \cite{KLMI,KLMII}. The proof in each range first chooses a longest cycle
	and a path with a prescribed relation to it. We use the degree-sum condition when a change to the path moves
	an endpoint to the vertex of lower degree. Since $\binom{k-1}{r-1}=k-1$ when $k=r+1$,
	Section~\ref{sec:small} proves Theorem~\ref{thm2} and the case $k=r+1$ of Theorem~\ref{thm1}.
	Section~\ref{large:sec:large} proves Theorem~\ref{thm1} for $k\ge r+2$.
	
	\section{Proof for \texorpdfstring{$k\le r+1$}{k <= r+1}}\label{sec:small}
	
	Since the incidence graph is $2$-connected, every vertex of $H$ has degree at least two. Simplicity then gives $r<n$, since there is only one possible edge when $r=n$. Suppose $3\le k\le r+1$ and $c=c(H)<\min\{2k,m\}$. Let
	$C$ be a longest Berge cycle. By \cite[Proposition~8]{KLMI}, $c\ge\min\{4,m\}$. Since $c<m$, we have $c\ge4$.
	By \cite[Theorem~10]{KLMII}, $\delta(H)<k$. The degree-sum condition allows exactly one vertex $z$ of degree
	below $k$. Let $a=d_H(z)$. Since $H$ is $2$-connected and $\sigma_2(H)\ge2k-1$,
	\begin{equation}\label{eq1}
		2\le a\le k-1,\qquad d_H(v)\ge 2k-1-a\ge k\quad(v\ne z).
	\end{equation}
	Call a vertex other than $z$ high. If some high vertex has degree $k$, then \eqref{eq1} gives $a=k-1$.
	
	We will also use the following bound, valid whenever $\sigma_2(H)\ge2k-1$. For a set $U\subseteq V(H)$ of size
	$t\ge2$, let $a_1\le a_2$ be the two smallest degrees in $U$. Then $a_1+a_2\ge2k-1$ and $a_2\ge k$, so
	\begin{equation}\label{eq2}
		\sum_{v\in U}d_H(v)\ge a_1+a_2+(t-2)a_2\ge kt-1.
	\end{equation}
	Taking $U=V(H)$ gives $rm\ge kn-1$. If $n\ge2r$, then
	$rm\ge2rk-1>r(2k-1)$, so $m\ge2k$. Thus the bound $c(H)\ge\min\{2k,m\}$ also gives the strengthened
	conclusion of Theorem~\ref{thm2} and the conclusion of Theorem~\ref{thm1} when $k=r+1$.
	
	Let $C=v_1,e_1,v_2,\ldots,v_c,e_c,v_1$.
	An ordinary lollipop is a pair $(C,P)$ with
	\[
	P=u_1,f_1,u_2,f_2,\ldots,f_\ell,u_{\ell+1},
	\qquad u_1=v_c,
	\]
	whose defining vertices meet $V(C)$ only in $u_1$ and whose defining edges avoid $E(C)$.
	A partial lollipop has
	\[
	P=f_1,u_2,f_2,\ldots,f_\ell,u_{\ell+1},\qquad f_1=e_c,
	\]
	whose defining vertices avoid $V(C)$ and whose defining edges meet $E(C)$ only in $f_1$. Here $u_2\in f_1$.
	Let $W=\{u_2,\ldots,u_{\ell+1}\}$. Since $c<n$ and the incidence graph is connected, a shortest path from a node
	of the incidence cycle of $C$ to a vertex of $H$ outside $C$ gives an ordinary or a partial lollipop. This
	holds for every longest cycle. To choose a best lollipop, maximize the following four quantities in order, keeping each earlier maximum. We refer to the four rules as (R1)--(R4):
	\[
	|V(C)|,\quad |W|,\quad
	\sum_{e\in E(C)\setminus E(P)}|e\cap W|,\quad
	|\{f\in E(P)\setminus E(C):f\subseteq W\}|.
	\]
	
	A disjoint cycle--path pair (dcp) has $V(C)\cap V(P)=\varnothing$ and $E(C)\cap E(P)=\varnothing$. A disjoint
	cycle--cycle pair (dcc) has the same disjointness, with a Berge cycle in place of $P$. For either kind put
	$W=V(P)$, $\ell=|W|$, and
	optimize the two kinds together by
	\[
	\begin{split}
		&|V(C)|,\quad |W|,\quad \sum_{e\in E(C)}|e\cap W|,\quad
		{\bf1}_{\{P\text{ is a cycle}\}},\\
		&|\{f\in E(P):W\subseteq f\}|.
	\end{split}
	\]
	These are (S1)--(S5). The first four criteria are from \cite{KLMII}.
	In the final pair analysis, $\ell\le k-1\le r$: if $\ell<r$,
	no label is contained in $W$, while if $\ell=r$, either
	containment means equality. Thus (S5) also preserves the last
	criterion of \cite{KLMII}. A pair is $j$-good if it is optimal
	under its first $j$ criteria. Deleting one label of the second
	cycle of a best dcc preserves its first three criteria.
	
	For any pair, put $H'=H-E(C)-E(P)$, whose labels are called
	unused. For a subhypergraph $K$, let $N_K(v)$ consist of all vertices other than $v$ lying with $v$ in an edge of $K$, and let $N_K[v]=N_K(v)\cup\{v\}$. For a vertex set $U$, let $N_K(U)=\bigcup_{v\in U}N_K(v)$. Whenever the subscript of $d$ is a path or a cycle, we count only its defining edges. A cyclic interval of vertices or edges consists of consecutive positions in the cyclic order of $C$.
	We use the degree-independent structural properties and rotations
	in \cite[Claims 15--19 and Lemma 20]{KLMII}, and the cyclic-spacing
	inequalities in \cite[Claims 33--38]{KLMII}, with the required
	optimization and endpoint conditions specified at each use.
	
	For a lollipop with endpoint $x=u_{\ell+1}$, put
	\[
	S_1=N_{H'}(x)\cap V(P),\qquad
	S_2=\{u_i:1\le i\le\ell,\ x\in f_i,\ u_i\notin S_1\},
	\qquad S=S_1\cup S_2.
	\]
	For a partial lollipop, $u_1=v_c$ is auxiliary.
	When $S\ne\varnothing$, let $i_1$ be the least index with $u_{i_1}\in S$, and put $\beta=i_1$
	if $u_{i_1}\in S_1$, and $\beta=i_1+1$ otherwise.
	A vertex is eligible if it is the endpoint of some best lollipop.
	We first bound lollipops and disjoint paths, then exclude singleton
	paths and the remaining pairs with $2\le\ell\le k-1$.
	
	\subsection{Short lollipops and disjoint paths}
	
	\begin{lemma}\label{lem1}
		Every best lollipop $(C,P)$ has $|V(P)\setminus V(C)|<k$.
	\end{lemma}
	
	\begin{proof}
		Suppose that $\ell\ge k$, and write $x=u_{\ell+1}$.
		By \cite[Claim~18]{KLMII},
		\begin{equation}\label{eq3}
			d_{C-P}(x)=0,\qquad
			N_{H'}(x)\subseteq
			\begin{cases}
				W\cup\{u_1\},&\text{for an ordinary lollipop},\\
				W,&\text{for a partial lollipop}.
			\end{cases}
		\end{equation}
		We use the following degree-independent consequences of
		\cite[Claims~23 and~25]{KLMII}. If $|S|\ge k$, then the
		lollipop is partial, $x\in f_1$, and $|S|=k$. Some internal
		label $f_j$, $j\ge\beta$, meets $V(C)$, and $x$ lies
		in every such label. Each $u_i\in S$ yields a best tail with
		the same $C,f_1$ and endpoint $u_{i+1}$; for $i=1$ this
		is reversal, and for $i=\ell$ the original tail.
		For completeness, the equality $|S|=k$ follows from the proof
		of Claim~23: its cycle has at least $|S|-1$ outside vertices
		and at least $c-(k-1)$ vertices of $C$.
		
		A high endpoint can always be chosen. If $x=z$, take a label
		through $z$ other than $f_\ell$, using $d_H(z)\ge2$.
		A path label permits rotation, or reversal if it is $f_1$.
		If an unused label is contained in $W$, then $r\ge3$ gives a neighbor other than the predecessor, and
		\cite[Claim~19(b)]{KLMII} gives a rotation.
		The only remaining possibility is an ordinary tail and an unused
		label $g$ containing $u_1$; use
		\[
		u_1,g,z,f_\ell,u_\ell,\ldots,f_2,u_2.
		\]
		Here $W$ and (R1)--(R3) are unchanged, and both the deleted
		and inserted initial labels contain $u_1$, preserving (R4).
		Every resulting endpoint is high.
		
		If the current endpoint is high and $|S|\le k-1$, then
		\[
		|S_1|\le k-2,\qquad d_P(x)\le k-1,\qquad
		d_{H'}(x)\le\binom{k-2}{r-1}.
		\]
		Indeed, if $|S_1|=k-1$, then $S_1=S$. The proof of
		\cite[Lemma~21(B)]{KLMII} after Claim~26 applies starting with
		this equality: its aligned-path argument and Claims~27--28 use
		only the fixed tail and its 3-good rotations, and use a degree
		bound only at $x$, to rule out
		$d_H(x)\le\binom{k-1}{r-1}<k$.
		The other two bounds count the distinct predecessors on the path and the possible unused edges.
		Thus a high endpoint has $|S|\ge k$ when $r\ge k$.
		When $r=k-1$ and $|S|\le r$, the bounds instead force
		\begin{equation}\label{eq4}
			d_H(x)=k,\qquad d_P(x)=r,\qquad d_{H'}(x)=1.
		\end{equation}
		For $K_x=\{u_i:x\in f_i,\ 1\le i\le\ell\}$, we then
		have $|K_x|=r$, $K_x\subseteq S$, and hence
		\begin{equation}\label{eq5}
			S_1\subseteq K_x.
		\end{equation}
		
		\emph{The boundary exchange.}
		Suppose $r=k-1$, the endpoint is high, $|S|\le r$, and its
		unique unused label $e$ lies in $W$. The argument through
		(8) in \cite[proof of Lemma~11, Case~1]{KLMII} gives
		\begin{equation}\label{eq6}
			e=\{u_{\ell-r+2},\ldots,u_{\ell+1}\}.
		\end{equation}
		We specify the local hypotheses and the endpoint convention in
		that argument. Let $j=\min\{h:u_h\in e\}$ and
		$Y=P[u_j,x]$. The aligned paths supplied by Lemma~20 meet
		$Y$ at $u_j,u_i$, with $i>j$. With
		$\alpha=\max\{h<i:u_h\in e\}$, its first cycle contains
		$U=\{u_j,\ldots,u_\alpha\}\cup\{u_i,\ldots,x\}\supseteq e$
		and at least $c-r$ core vertices, forcing $U=e$.
		If $e$ is not consecutive, its two displayed reroutings use
		$x\in f_j$, supplied by \eqref{eq5},
		and include all of $Y$, hence at least $r+1$ outside vertices.
		When $i=\ell+1$, the rerouting that uses $f_{i-1}$ has an
		empty final suffix; if the second aligned path avoids $f_{i-1}$,
		follow it by the reversed segment $Y$. These give the same
		contradiction. This argument uses the degree only at $x$.
		
		Now exchange $e$ with $f_\ell$. Criterion (R4) forces
		$f_\ell\subseteq W$, and the new tail is best with the
		same endpoint. If its $|S|\le r$ as well, applying
		\eqref{eq6} to its unique unused label
		$f_\ell$ makes the two labels equal, a contradiction.
		
		Every high endpoint of a best partial tail belongs to $f_1$.
		For $r\ge k$ this follows from the endpoint reductions.
		For $r=k-1$, an endpoint outside $f_1$ has $|S|\le r$
		both before and after the boundary exchange, so is impossible.
		Consequently, $|S|\ge k$ at any endpoint forces $r\ge k+1$:
		its $k$ distinct eligible successors include at least $k-1$
		high vertices, all in $f_1$, together with two core vertices.
		
		\emph{The case $r\ge k$.}
		Choose a high endpoint. It has $|S|=k$, so the preceding
		observation gives $r>k$. Since $u_1\in S_2$, an unused label
		would supply $r-1\ge k$ additional vertices of $S_1$.
		Thus every high endpoint satisfies
		\[
		d_{H'}(x)=0,\qquad S=S_2,\qquad d_H(x)=d_P(x)=k.
		\]
		By \eqref{eq1}, $d_H(z)=k-1$.
		
		First suppose both ends of the outside tail are high. Reversal
		preserves $C,f_1$ and all four criteria, and $\beta=2$ in
		both directions. Choose an internal core-contact label $f_j$,
		so $x\in f_j$ and $u_j\in S$. Let $p<j$ be the largest index with $u_p\in S$. Such an index exists because $u_1\in S$. Choose a vertex $w\in f_j\cap V(C)$, and choose an end $v$ of the path $C-f_1$ farthest from $w$ on that path. The $v,w$ segment of $C-f_1$ contains at least $\lceil(c-1)/2\rceil+1\ge c-(k-1)$ vertices, since $c\le2k-1$.
		
		Starting at $v$, follow the tail through $u_p$, then use $f_p$ to reach $x$. When $p=1$, start with $v,f_1,x$. From $x$, follow the tail in reverse through $u_{j+1}$, then use $f_j$ to reach $w$. These segments use distinct labels since $p<j$. Their outside defining vertices include $x$ and all vertices of $S\setminus\{u_1,u_j\}$. Together with the chosen segment of $C-f_1$, they form a cycle. If any of $u_{j+1},\ldots,u_\ell$ were outside $S$, this cycle would contain at least $k$ outside vertices and at least $c-(k-1)$ vertices of $C$, a contradiction. Thus $\{u_j,\ldots,u_\ell\}\subseteq S$. Reversing the tail and using the same edge $f_j$ gives the corresponding inclusion from the other end. By \cite[Claim~25]{KLMII}, every vertex of $W$ is eligible.
		
		Thus all high vertices of $W$ lie in $f_1$, giving
		$\ell\le r-1$ and (R4) equal to zero. If a high vertex of
		$f_\ell$ lies outside $V(C)\cup W$, replace $x$
		by it. Equation~\eqref{eq3} prevents a decrease
		of (R3), and (R4) remains zero, so it too lies in $f_1$.
		By \cite[Claim~24]{KLMII}, the last label has at most the core
		vertex $v_*=v_{\lceil c/2\rceil}$. Unless a contradiction
		already follows, uniformity forces $z\notin V(C)$ and
		\[
		f_\ell=(f_1\setminus V(C))\cup\{z,v_*\},\qquad
		|f_1\cap V(C)|=2,\qquad z\notin f_1.
		\]
		Reversal has the same $C,f_1,v_*$, so it gives the same formula
		for $f_2$. This makes $f_2=f_\ell$, impossible since
		$\ell\ge k\ge3$.
		
		To obtain two high ends, only the case $u_2=z$ needs attention.
		Reverse the tail. If $d_H(z)\ge3$, an incidence other than
		$f_1$ and the last label permits rotation, or Claim~19(b) with
		an unused label in $W$, while retaining the high first vertex.
		The remaining case is $d_H(z)=2$, hence $k=3$, and in the
		original orientation
		\[
		P=f_1,z,f_2,u_3,\ldots,u_{\ell+1}
		\]
		the only labels through $z$ are $f_1,f_2$.
		For any internal core-contact label $f_j$, its prefix and the
		reversed suffix from $f_1$ have respectively $j-1$ and
		$\ell-j+1$ outside vertices. Thus
		\[
		\max\{j-1,\ell-j+1\}\le\left\lfloor\frac{c-1}{2}\right\rfloor\le2,
		\]
		forcing $c=5$, $\ell\in\{3,4\}$, and every core contact
		to occur at $v_3$; for $\ell=4$, only $f_3$ meets the core.
		If $\ell=3$, the high endpoint lies in all three path labels,
		so rotation at $f_2$ puts $u_3$ in $f_1$.
		If $\ell=4$, rotation at the core-contact label $f_3$ puts
		$u_4$ in $f_1$. In either case $f_1$ contains $z$, two
		high outside vertices, and two core vertices; hence $r\ge5$
		and (R4) is zero. Endpoint replacement therefore puts every
		external vertex of the last label in $f_1$.
		For $\ell=3$, that label avoids $z$, has at most one core
		vertex, and all its outside vertices lie in $f_1$.
		For $\ell=4$, it avoids $C\cup\{z\}$, and only $u_3$
		could fail to lie in $f_1$. Either way, $f_1$ contains at
		least $r-1$ outside vertices and two core vertices, a contradiction.
		
		\emph{The case $r=k-1$.}
		The earlier rank bound gives $|S|\le r$ for every best long
		tail. Thus \eqref{eq4} and
		\eqref{eq5} hold at every high
		endpoint, and \eqref{eq1} gives $d_H(z)=r$.
		The boundary exchange excludes an unused label contained in
		$W$ at a high endpoint. Every high-ended best tail is
		therefore ordinary, its unique unused label contains $u_1$,
		and \eqref{eq5} gives $x\in f_1$.
		
		Fix such a tail and put
		\[
		\mathcal Y=\{u_{i+1}:x\in f_i,\ 1\le i\le\ell\}.
		\]
		Its $r$ distinct vertices are eligible with the same $f_1$
		by rotation, reversal, or keeping the tail. Every high member
		lies in $f_1$. Since $u_1\in f_1$, uniformity forces
		\begin{equation}\label{eq7}
			z\in\mathcal Y,\qquad
			f_1=\{u_1\}\cup(\mathcal Y\setminus\{z\}),\qquad
			z\notin f_1,\qquad u_2\ne z.
		\end{equation}
		This holds for every high-ended best long tail.
		
		Rotate to endpoint $z$, retaining $f_1$ and its high first
		outside vertex $u_2$. If an unused label $g$ through $z$
		contains $u_1$, reversing the tail and replacing its first
		label by $g$ preserves all four criteria. Its high endpoint
		contradicts \eqref{eq7}, since $z\in g$.
		Otherwise $g\subseteq W$; use it to rotate to a high endpoint,
		choosing a neighbor other than the predecessor. Criterion (R4)
		forces the deleted path label into $W$. It is now the unique
		unused label at a high endpoint, again contradicting the boundary
		exchange.
		
		Hence $z$ has no unused label. By
		\eqref{eq3}, all its $r$ labels are path labels,
		and none is $f_1$. Their $r$ distinct successors are eligible;
		one is $z$, and the other $r-1$ are high and lie in $f_1$.
		None is $u_2$, whose preceding label $f_1$ avoids $z$.
		Together with $u_1,u_2$, they give $|f_1|\ge r+1$, the final
		contradiction.
	\end{proof}
	
	We next prove that every $2$-good dcp has fewer than $k$ defining vertices on its path. We use the following
	endpoint form of \cite[Lemma~12$'$]{KLMII}. If $(C,Q)$ is a $2$-good dcp, $|V(Q)|\ge t$, $2\le t\le r+1$, and
	one endpoint of $Q$ has degree at least $t$, then there is a lollipop with core $C$ and at least $t$ path
	labels. The published lemma assumes a minimum-degree condition. We derive the form needed here.
	
	Orient $Q=u_1,f_1,\ldots,f_{q-1},u_q$ with $d_H(u_1)\ge t$,
	and suppose no such lollipop exists. No label outside $E(Q)$
	through either endpoint meets $V(C)$, since otherwise it
	adjoins the whole path to $C$. By 2-goodness, every unused
	label through either endpoint is therefore contained in $V(Q)$.
	If an unused label through $u_1$ exists, simplicity either
	gives one containing $u_1,u_p$ with $p\ge r+1$, or the
	unique such label is $h=\{u_1,\ldots,u_r\}$. In the latter
	case replace $f_1$ by $h$. This preserves 2-goodness and
	the endpoints; the same containment observation now puts the
	unused $f_1\ne h$ inside $V(Q)$, so it contains some
	$u_p$ with $p\ge r+1$.
	
	In the incidence graph, take a shortest path $R$ from a node of the incidence cycle of $C$ to a defining
	vertex $u_j$ of $Q$. The initial node is its only node on the incidence cycle. If $R$ uses a defining edge of
	$Q$, that edge is its penultimate node, since it is adjacent to two defining vertices of $Q$. If this edge is
	$f_i$, we may end $R$ at $u_i$, so that $i=j$.
	If $j\ge t$, append $Q[u_j,u_1]$.
	Otherwise, when $u_1$ has no unused label, take the largest
	$p$ with $u_1\in f_p$ and put $h=f_p$; the endpoint
	containment observation gives $p\ge d_H(u_1)\ge t$.
	When an unused label exists, use the label $h$ and index
	$p\ge r+1\ge t$ obtained above. Here $h\notin E(R)$:
	an unused $h\subseteq V(Q)$ cannot occur before the first
	arrival in $V(Q)$, while a path label $h=f_p$ has $p>j$.
	In either case
	\[
	Q[u_j,u_1],\ h,\ Q[u_p,u_{j+1}]
	\]
	has $p\ge t$ defining vertices and avoids $f_j$.
	Appending it to $R$ gives the required lollipop, ordinary or partial according as the initial node of $R$ is a
	defining vertex or a defining edge of $C$. This proves the endpoint form.
	
	In our application, a path on at least two vertices has a high
	endpoint. Taking $t=k$ and using \eqref{eq1}, the preceding assertion
	and Lemma~\ref{lem1} show that every 2-good dcp has
	fewer than $k$ vertices.
	
	\subsection{A disjoint path outside a longest cycle}
	
	We prove that some longest cycle has a disjoint Berge path on at least
	two defining vertices. Suppose otherwise. Then, for every longest
	cycle $C^*$,
	\begin{equation}\label{eq8}
		|e\setminus V(C^*)|\le1\qquad(e\notin E(C^*)).
	\end{equation}
	Every longest cycle has at least two outside vertices, since
	$n>2k$ and $c=c(H)\le2k-1$.
	
	Choose a longest cycle $C=v_1,e_1,\ldots,v_c,e_c,v_1$ first to
	omit $z$, if possible, and then choose a high outside vertex $u$
	and the cycle to maximize $b=d_C(u)$. Put
	\[
	H'=H-E(C),\qquad A=N_{H'}(u),\qquad \alpha=|A|,
	\qquad B=\{e_i:u\in e_i\}.
	\]
	The proof of \cite[Claim 16(b)]{KLMII} applies to this local choice: its
	only optimization-dependent exchange fixes both $V(C)$ and $u$,
	so it preserves the priority of omitting $z$ and increases $b$.
	Together with Claim 16(a) and \eqref{eq8}, it gives
	\begin{equation}\label{eq9}
		A\subseteq V(C),\qquad 2\alpha+b\le c,
		\qquad k\le d_H(u)\le\binom{\alpha}{r-1}+b.
	\end{equation}
	
	$T\subseteq V(C)$ is $(u,C)$-expanding if every two distinct
	vertices of $T$ can be joined by a Berge path whose labels
	avoid $E(C)$ and whose internal defining vertices avoid
	$V(C)\cup\{u\}$. Thus $g\cap V(C)$ is expanding for every
	unused label $g$; so is $N_{H'}(w)\cap V(C)$ for any outside
	vertex $w\ne u$. We use the bounds in \cite[Claims 30--31]{KLMII}
	for such sets.
	
	Suppose first that $d_{H'}(u)\ge2$. Simplicity gives
	$\alpha\ge r$; hence \eqref{eq9} forces
	\[
	r=k-1,\qquad c=2r+1,\qquad \alpha=r,
	\qquad b=1,\qquad d_{H'}(u)=r.
	\]
	Thus every $r$-set in $A\cup\{u\}$ containing $u$ is an
	unused label. Relabel so that
	$B=\{e_c\}$ and $A=\{v_2,v_4,\ldots,v_{2r}\}$.
	The structural Claim 32 of \cite{KLMII} applies: an internal odd vertex
	$v_i$ belongs to no cycle label except $e_{i-1},e_i,e_c$, and
	$N_{H'}(v_i)\cap V(C)\subseteq A$.
	
	There are $r-1$ internal odd vertices, and $e_c$ contains at
	most $r-3$ of them because it already contains $u,v_1,v_c$.
	Choose a high internal odd vertex $v_i\notin e_c$. Its unused
	degree is at least $r-1\ge2$. The complete link at $u$ permits
	replacing $v_i$ by $u$ using two unused labels, producing a
	longest cycle $C_1$. Every old unused label through $v_i$
	remains unused for $C_1$, since it cannot contain $u$.
	By \eqref{eq8} it contains no old outside vertex;
	thus its other vertices lie in $A$.
	The removed labels $e_{i-1},e_i$ likewise contain no old
	outside vertex, by \eqref{eq8} applied to $C_1$.
	If both were contained in $A\cup\{v_i\}$, simplicity would give
	$d_H(v_i)\le r$. Hence Claim 32 forces one, say $f$, to
	contain $v_1$ or $v_c$; by symmetry take $v_1\in f$.
	Among at least two unused labels through $v_i$, one, say $g$,
	contains $v_2$, since only one $r$-subset of
	$A\cup\{v_i\}$ containing $v_i$ omits $v_2$.
	Replacing $v_1,e_1,v_2$ in $C_1$ by
	$v_1,f,v_i,g,v_2$ gives a longer cycle, a contradiction.
	
	If $d_{H'}(u)=1$, then $\alpha=r-1$, and
	\eqref{eq9} gives
	\[
	k\le d_H(u)\le1+c-2(r-1)\le2k-2r+2.
	\]
	Consequently $r=3,k=4,c=7,b=3$. The unique unused label is,
	after relabelling, $h=\{u,v_1,v_j\}$, where $j\in\{5,6\}$,
	and $B=\{e_2,e_3,e_t\}$, with $t=6$ for $j=5$ and
	$t=4$ for $j=6$. Replace $v_3$ by $u$ in the cycle.
	For the new outside vertex $v_3$, apply Claim 30 and its
	moreover clause to the expanding set $h$, and then Claim 16(a).
	The only possible incident cycle labels are $e_2,e_3$: the
	remaining candidate $e_t$ already contains its two defining
	vertices and $u$. The only possible unused label is
	$\{v_3,v_1,v_j\}$. Hence $d_H(v_3)\le3$, so $v_3=z$.
	The new longest cycle omits $z$, contradicting the first priority.
	
	We have proved
	\begin{equation}\label{eq10}
		d_{H'}(u)=0,\qquad b=d_H(u)\ge k.
	\end{equation}
	
	Every other outside vertex $w$ belongs to at most one unused
	label. Indeed, two such labels have an expanding core union $W$
	of size at least $r$. Two consecutive vertices of $W$ must belong to the same exclusive part of one of the two labels. Otherwise, distinct labels can be used to insert $w$ between them. Both exclusive parts are nonempty. Thus $W$ has at least two cyclic intervals. If $|W|=r$, each exclusive part has size one, so $W$ is independent.
	Claim 31(ii) gives, respectively,
	\[
	b\le c-2r+2\le k-1,
	\qquad b\le c-r-1\le k-1,
	\]
	contrary to \eqref{eq10}. Both inequalities use
	$r\ge3$ and $k\le r+1$.
	
	Let $q$ be the number of cyclic intervals of $B$.
	The set $B$ is proper: an unused label exists because $m>c$,
	and its at least two core vertices would contradict Claim 30 if
	$B=E(C)$. For every unused label $g$, its core is expanding,
	so Claim 31(i) gives
	\begin{equation}\label{eq11}
		r-1\le|g\cap V(C)|\le c-b-q+2\le k+1-q\le k.
	\end{equation}
	We will also use the following immediate form of Claim 30: if
	$B=\{e_1,\ldots,e_b\}$, an expanding set $W$ containing
	$v_i$, $2\le i\le b$, satisfies
	\begin{equation}\label{eq12}
		W\setminus\{v_i\}\subseteq\{v_{b+2},\ldots,v_c\}.
	\end{equation}
	
	If $r\ge k+2$, \eqref{eq11} is impossible.
	If $r=k+1$, equality holds throughout:
	$c=2k-1,b=k,q=1$, and every unused core has size $k$.
	By \eqref{eq12}, every unused label is
	$F\cup\{w\}$, where
	\[
	F=\{v_{k+1},\ldots,v_c,v_1\},\qquad |F|=k.
	\]
	Claim 16(a) restricts the cycle labels through $w$ to
	$e_2,\ldots,e_{k-1}$. Together with its unused degree at most
	one, this gives $d_H(w)\le k-1$, so $w=z$.
	Simplicity leaves a single unused label $g=F\cup\{z\}$.
	Since $d_H(u)=k$, \eqref{eq1} gives $d_H(z)=k-1$, so $z$
	belongs to every $e_2,\ldots,e_{k-1}$. Now
	\[
	v_1,g,z,e_2,v_2,e_1,u,e_3,v_4,e_4,\ldots,v_c,e_c,v_1
	\]
	is a cycle of length $c+1$, also when $k=3$.
	
	It remains to consider $r\in\{k-1,k\}$. Let $Z$ be the
	unused labels contained entirely in $V(C)$. By
	\eqref{eq8}, \eqref{eq10}, and the
	outside unused-degree bound,
	\[
	|Z|\ge(m-c)-(n-c-1)=m-n+1.
	\]
	Taking $U=V(H)$ in \eqref{eq2} gives $m\ge n$ when $r=k$,
	and $m\ge n+\lceil(n-1)/r\rceil\ge n+3$ when $r=k-1$.
	Therefore
	\[
	|Z|\ge1\quad(r=k),\qquad |Z|\ge4\quad(r=k-1).
	\]
	Applying Claim 31(i) to a member of $Z$ yields
	$q\le k-r+1$.
	
	If $r=k$, equality forces $c=2k-1,b=k,q=1$, and
	\eqref{eq12} forces every member of $Z$ to be
	$F=\{v_{k+1},\ldots,v_c,v_1\}$. Replace $e_{c-1}$ by
	$F$. This preserves the defining vertex set, both priorities,
	and the positions of $B$. The same count supplies a pure-core
	unused label, which the same classification forces to be $F$.
	But $F$ is now used, a contradiction.
	
	\emph{The boundary $r=k-1$.}
	Here $|Z|\ge4$ and $q\le2$. Suppose $q=2$, and write
	\[
	B=\{e_1,\ldots,e_{i_1}\}\cup\{e_{i_2},\ldots,e_{i_3}\},
	\qquad i_1+2\le i_2\le i_3\le c-1.
	\]
	Claim 31 forces $c=2k-1,b=k$. Claim 30 excludes from each
	member of $Z$ the internal vertices of these two intervals:
	one such vertex would leave fewer than $r-1$ possible companions.
	Thus $Z$ is contained in the family
	\[
	\mathcal F=\{F\setminus\{a,b\}:
	a\in\{v_1,v_{i_2}\},\ b\in\{v_{i_1+1},v_{i_3+1}\}\},
	\quad
	F=\{v_{i_1+1},\ldots,v_{i_2}\}
	\cup\{v_{i_3+1},\ldots,v_c,v_1\}.
	\]
	Indeed, $|F|=r+2$, and Claim 30 permits at most one vertex
	from each of the two displayed boundary pairs. Since
	$|Z|\ge4=|\mathcal F|$, we have $Z=\mathcal F$.
	The member $g_*=F\setminus\{v_{i_2},v_{i_1+1}\}$ contains
	$v_c,v_1$. Replace $e_c$ by $g_*$. Both priorities and
	the defining order of $B$ are unchanged, so the same argument
	forces the new pure-core unused family to equal $\mathcal F$.
	This would make $g_*$ unused, a contradiction.
	
	Hence $q=1$ for every pair optimal under the two primary
	priorities. Let $B=\{e_1,\ldots,e_b\}$. If $b\ge k+1$,
	\eqref{eq12} excludes internal interval vertices
	from every member of $Z$. All these labels then lie in a set
	of size at most $r$, contrary to $|Z|\ge4$. Therefore
	$b=k$. Set
	\[
	F=\{v_{k+2},\ldots,v_c\},\quad
	F^0=F\cup\{v_{k+1},v_1\},\quad
	B''=\{e_{k+2},\ldots,e_{c-1}\}.
	\]
	With the defining order and $e_1,\ldots,e_k$ fixed, maximize
	first the number of remaining cycle labels contained in $F^0$,
	and then the number of labels of $B''$ containing $F$.
	These choices preserve the two primary priorities.
	
	Suppose $g\in Z$ contains $v_i$, $2\le i\le k$.
	Equation \eqref{eq12} gives
	$c=2k-1$, $|F|=r-1$, and $g=F\cup\{v_i\}$.
	The label $g$ can replace any member of $B''$. The two
	additional choices consequently force each such member either
	to lie in $F^0$ or to contain $F$; in either case it avoids
	$v_i$, by simplicity. Also every member of $Z\setminus\{g\}$
	avoids $v_i$.
	
	Form $C'$ by substituting $u$ for $v_i$ and $g$ for
	$e_{c-1}$. If an old unused label not in $Z$ contained
	$v_i$, it would have an old outside vertex $w\ne u$.
	It remains unused for $C'$, with both $v_i,w$ outside,
	contradicting \eqref{eq8}. The other possible unused
	labels through $v_i$ are excluded above, including the newly
	unused $e_{c-1}\in B''$. Hence
	$d_{H-E(C')}(v_i)=0$.
	If $v_i=z$, the first priority improves. Otherwise $v_i$
	is high and the first priority is unchanged; maximality of
	$b=k$ forces $d_{C'}(v_i)=k$. Thus $(C',v_i)$ is optimal
	under the two primary priorities. Its incident cycle labels form
	one interval and include $g$, so $v_i$ belongs to $e_c$
	or $e_{c-2}$.
	
	Start now with the old cycle with only $v_i$ replaced by $u$,
	retaining all its labels. If $v_i\in e_c$, replace
	$v_c,e_c,v_1$ by $v_c,g,v_i,e_c,v_1$. If
	$v_i\in e_{c-2}$, replace $v_{c-2},e_{c-2},v_{c-1}$
	by $v_{c-2},e_{c-2},v_i,g,v_{c-1}$. Either insertion gives
	a longer cycle. Consequently every member of $Z$ lies in
	$F^0$.
	
	Now $|Z|\ge4$ forces $|F^0|=r+1$, $c=2k-1$, and
	$|B''|=r-2$. Among four distinct $r$-subsets of an
	$(r+1)$-set, at least one contains any prescribed pair, since
	at most two omit one of its vertices. Each label of $B''$ can
	therefore be replaced at its defining pair by a member of $Z$.
	The first additional choice forces every label of $B''$ into
	$F^0$. This gives at least $r-2+4=r+2$ distinct
	$r$-subsets of an $(r+1)$-set, a contradiction.
	
	This proves the required nontriviality of the disjoint path.
	
	\subsection{Excluding best disjoint pairs}
	
	Suppose that an optimal pair $(C,P)$ is a dcc-pair, with
	\[
	P=u_1,f_1,u_2,\ldots,u_\ell,f_\ell,u_1,
	\qquad 2\le\ell\le k-1\le r,
	\qquad c\le2k-1.
	\]
	Let $W=V(P)$, $H'=H-E(C)-E(P)$, and
	\[
	B_j=\{e\in E(C):u_j\in e\},\qquad
	B(P)=\bigcup_{j=1}^{\ell}B_j.
	\]
	By \eqref{eq1}, $W$ contains a high vertex. By \eqref{eq2},
	\begin{equation}
		\sum_{u\in W}d_H(u)\ge k\ell-1.
		\label{eq13}
	\end{equation}
	
	Deleting any label of $P$ gives a 3-good dcp-pair.
	To apply \cite[Claim 18]{KLMII} to an unused label meeting $W$,
	delete a label of $P$ incident with a vertex in that intersection.
	For a label of $P$ itself, an extra vertex outside $V(C)\cup W$
	would extend the path obtained by deleting it and improve (S2).
	Thus every label of $E(P)\cup E(H')$ meeting $W$ is contained
	in $V(C)\cup W$.
	
	The union of the core parts of all these labels is independent
	on $C$. To see this from Claim 16(b), if two labels belong to
	$P$, delete one of them so that it becomes unused; if only one
	belongs to $P$, delete that one. The resulting dcp-pair is
	3-good. The same-label case is covered by the same operation.
	
	If an unused edge $g$ contains $W$, rule (S5) forces every
	label of $P$ to contain $W$. Indeed, replacing a label
	$f$ not containing $W$ by $g$ preserves (S1)--(S4).
	The number of labels containing $W$ increases, contrary to (S5).
	
	For nonempty $I,A\subseteq V(C)$, with $I$ independent and
	each distinct $x\in I,y\in A$ at cyclic distance at least
	$d\ge3$, we use
	\begin{equation}\label{eq14}
		c\ge
		\begin{cases}
			d|I|,&A=I,\ |I|\ge2,\\
			2|I|+(d-2)(|A|+1),&A\subsetneq I,\\
			d(|I|+1),&I\subsetneq A,\\
			2|I|+|A|+2d-3,&I\setminus A\ne\varnothing\ne A\setminus I.
		\end{cases}
	\end{equation}
	The first two bounds follow by counting the gaps between consecutive vertices of $I$, as in the proof of
	\cite[Claim~38]{KLMII}. If $A=I$, each gap has length at least $d$. If $A\subsetneq I$, at least $|A|+1$ gaps
	have an end in $A$, and each has length at least $d$. The third bound follows since any two vertices of
	$I\cup\{y\}$ for $y\in A\setminus I$ have cyclic distance at least $d$. For the last bound, let $p=|I\cap A|$,
	and let $u_J$ count the
	points of $A\setminus I$ inside an $I$-interval $J$.
	Every such interval has length at least $2+u_J$, or at least
	$3+u_J$ if it has an endpoint in $I\cap A$. Choose $J_0$ with
	$u_{J_0}>0$; its length is at least $2d+u_{J_0}-1$.
	If $p>0$, at least $p+1$ intervals have such an endpoint,
	since $I\setminus A\ne\varnothing$; at least $p$ are not
	$J_0$. Summing gives $c\ge2|I|+|A\setminus I|+2d-3+p$.
	When $|I|=1$, $p=0$ and the sole interval is the whole cycle.
	
	\emph{Case 1: an unused edge has a large core part.}
	Suppose that $g\in E(H')$ meets $W$ and
	$|g\cap V(C)|\ge k-\ell+1$. Orient $P$ so that
	$u_1\in g$, choosing between its two directions so that
	\[
	|f_\ell\cap V(C)|\ge r-\ell,
	\quad\text{and}\quad
	|f_\ell\cap V(C)|\ge1\ \text{if }\ell=r.
	\]
	The latter choice is possible because the two labels incident
	with $u_1$ are distinct and at most one can equal $W$.
	Let $I=g\cap V(C)$, $A=f_\ell\cap V(C)$.
	Deleting $f_\ell$ and applying \cite[Claim 17(c)]{KLMII} shows that
	distinct vertices in $I$ and $A$ have distance at least
	$\ell+1$. Apply \eqref{eq14} with $d=\ell+1$.
	
	If $I\subseteq A$, its first or third line gives
	\[
	c\ge(\ell+1)(k-\ell+1)\ge2k.
	\]
	If $A\subsetneq I$, it gives
	\[
	c\ge2(k-\ell+1)+(\ell-1)(|A|+1)\ge2k.
	\]
	For $\ell<r$, the last inequality follows from
	$(\ell-1)(r-\ell-1)\ge0$; for $\ell=r$, we have
	$k=r+1$ and $|A|\ge1$, giving equality with $2k$.
	Finally, if neither set contains the other, it gives
	\[
	c\ge2(k-\ell+1)+|A|+2\ell-1>2k.
	\]
	All three alternatives are impossible.
	
	\emph{Case 2: an unused edge contains $W$.}
	Let $g$ be such an edge. By (S5), all labels in
	$\mathcal E=E(P)\cup\{g\}$ contain $W$. Simplicity gives
	$\ell\le r-1$. Let $q=r-\ell\ge1$; the core parts are
	distinct $q$-sets. Choose three of them, $I_1,I_2,A$, and put
	$I=I_1\cup I_2$. Then
	\[
	|I|\ge q+1,\qquad |A|=q.
	\]
	For different labels $f,h\in\mathcal E$, arrange a path
	through $W$ using exactly the $\ell-1$ labels in
	$\mathcal E\setminus\{f,h\}$. This is possible because
	all these labels contain $W$. Maximality of $C$ implies
	that distinct vertices in the core parts of $f$ and $h$
	have distance at least $\ell+1$, just as in Claim 17(c).
	
	If $A\setminus I\ne\varnothing$, the sets are not nested,
	because $|A|<|I|$. The last line of
	\eqref{eq14} gives
	\[
	c\ge2(q+1)+q+2\ell-1=2r+q+1\ge2r+2,
	\]
	a contradiction. Hence $A\subsetneq I$. Three distinct
	singletons cannot satisfy this containment, so $q\ge2$.
	The second line of \eqref{eq14} now gives
	\[
	c\ge2|I|+(\ell-1)(q+1)\ge(\ell+1)(q+1).
	\]
	Together with $c\le2k-1\le2r+1$, this gives
	$(\ell-1)(q-1)\le1$. As $\ell,q\ge2$, we obtain
	\[
	\ell=q=2,\qquad r=4,\qquad k=5,\qquad c=9,
	\qquad |I|=3.
	\]
	These are all three core sets, and they are the three 2-subsets of $I$,
	so every vertex of $I$ belongs to at least two of them.
	Thus every two distinct vertices of $I$ have distance at
	least three; consequently, up to rotation,
	$I=\{v_1,v_4,v_7\}$.
	
	The labels of $\mathcal E$ give a two-label path from each
	vertex of $I$ to either vertex of $W$. Claim 17(b) therefore
	places both defining endpoints of any cycle label meeting $W$
	at distance at least two from all of $I$, impossible on this
	9-cycle. Structural independence also confines every non-cycle
	label meeting $W$ to $W\cup I$. A high vertex of $W$
	then belongs to at most $\binom{4}{3}=4<k=5$ labels,
	a contradiction.
	
	\emph{Case 3: unused edges meet $W$, but Cases 1 and 2 do not apply.}
	For each such edge $g$,
	\[
	|g\cap W|\le\ell-1,\qquad |g\cap V(C)|\le k-\ell.
	\]
	Uniformity and the structural confinement give
	$r\le k-1$, so necessarily
	\begin{equation}
		k=r+1,\qquad |g\cap W|=\ell-1,
		\qquad |g\cap V(C)|=r-\ell+1.
		\label{eq15}
	\end{equation}
	Let $A=(\bigcup E(P))\cap V(C)$. The distinct labels of
	$P$ are contained in $W\cup A$, so
	$|A|\ge r-\ell+1$. Fix $g$ and put
	$I=g\cap V(C)$. For any $f_j\in E(P)$, at least one
	of its two defining endpoints belongs to $g$, by \eqref{eq15}.
	Deleting $f_j$ and orienting the resulting path from that
	endpoint shows that distinct vertices in $I$ and
	$f_j\cap V(C)$ have distance at least $\ell+1$.
	Thus the same cross-distance holds between $I$ and $A$.
	If $I\subsetneq A$, the third line of
	\eqref{eq14} gives
	\[
	c\ge(\ell+1)(|I|+1)
	=(\ell+1)(r-\ell+2)\ge2r+2.
	\]
	If neither set contains the other, its last line gives
	\[
	c\ge2|I|+|A|+2\ell-1
	\ge3r+2-\ell\ge2r+2,
	\]
	a contradiction. As $|A|\ge|I|$, these exhaust $A\ne I$.
	Therefore $A=I$, and this common set is
	the core part of every unused edge meeting $W$. Its vertices
	have mutual distance at least $\ell+1$.
	
	If a label of $C$ meets $W$, every vertex of $I$
	has distance at least $\ell$ from its defining endpoints.
	For $\ell\ge3$, one of the two neighbours in $P$ of
	the incident vertex belongs to $g$; delete the corresponding
	label of $P$ and apply Claim 17(b). For $\ell=2$, the
	two neighbours coincide, so use a different argument: each label
	of $P$ contains $W$, and each vertex of $I=A$ belongs
	to such a label. Delete that label and use it as the unused label
	in Claim 17(b). This proves the same distance bound, including
	the two-vertex case.
	
	Every non-cycle label meeting $W$ is now an $r$-subset of
	the $(r+1)$-set $W\cup I$. By simplicity, each vertex of
	$W$ belongs to at most $r$ such labels.
	Let $b=|B(P)|$. If $b=0$, a high vertex of $W$ has degree
	at most $r<k$, a contradiction. If $b\ge1$, counting the intervals between
	consecutive vertices of $I$ gives
	\begin{equation}
		c\ge(\ell+1)(r-\ell+1)+\ell-1+b.
		\label{eq16}
	\end{equation}
	Indeed, an interval containing $b'$ labels of $B(P)$ has
	length at least $2\ell+b'$, whereas every other interval has
	length at least $\ell+1$. For $2\le\ell\le r-1$, the
	right side of \eqref{eq16} is at least $2r+2$: after using $b\ge1$,
	the difference from $2r+2$ is
	$(\ell-1)(r+1)-\ell^2\ge0$, by concavity and the endpoints.
	Thus only $\ell=r$, $|I|=1$, and $b=1$ can remain.
	
	The same simplicity bound and the two defining cycle vertices
	of the unique label in $B(P)$ give
	\[
	\sum_{u\in W}d_H(u)\le r^2+(r-2)
	=r(r+1)-2,
	\]
	contrary to \eqref{eq13}.
	
	\emph{Case 4: no unused edge meets $W$.}
	For each $j$, the set $B_j\cup B_{j+1}$ is nonempty:
	one of $u_j,u_{j+1}$ is high and has at least $k-\ell\ge1$
	labels on $C$. Let $I_j=f_j\cap V(C)$.
	Deleting $f_j$ yields a path whose endpoints are
	$u_j,u_{j+1}$, and Claim 17(b) places every vertex of $I_j$
	at distance at least $\ell$ from both defining endpoints of
	each label in $B_j\cup B_{j+1}$.
	Whenever $I_j\ne\varnothing$, its independence and Claim 36 give
	\[
	c\ge2|I_j|+2(\ell-1)+|B_j\cup B_{j+1}|.
	\]
	Consequently, for every $j$,
	\begin{equation}
		|I_j|\le k-\ell,
		\qquad
		|I_j|=k-\ell\ \Longrightarrow\ |B_j\cup B_{j+1}|\le1.
		\label{eq17}
	\end{equation}
	The assertion is automatic when $I_j=\varnothing$.
	
	Suppose first that every $f_j$ contains $W$.
	Simplicity gives $\ell\le r-1$, and the union
	$I=(\bigcup E(P))\cap V(C)$ has size at least $r-\ell+1$.
	The set $B(P)$ is nonempty because a high vertex has degree
	at least $k>\ell$. Since every path label contains $W$,
	we can arrange a path through all of $W$ after deleting any
	chosen label. Claim 17(b) therefore places each vertex of $I$
	at distance at least $\ell$ from every label of $B(P)$.
	Claim 36 gives
	\[
	c\ge2|I|+2(\ell-1)+|B(P)|.
	\]
	It follows that $k=r+1$, $|I|=k-\ell$, and
	$|B(P)|=1$. A high vertex then has degree at most
	$\ell+1\le r<k$, a contradiction.
	
	Finally, suppose that some $f_{j_0}$ does not contain $W$.
	By uniformity and confinement,
	\[
	|I_{j_0}|\ge r-\ell+1\ge k-\ell.
	\]
	Together with \eqref{eq17}, this forces $k=r+1$, equality, and
	$|B_{j_0}\cup B_{j_0+1}|\le1$. One of the two adjacent
	vertices is high and has at least $k-\ell$ labels on $C$.
	Thus $k-\ell=1$, and hence $\ell=r$.
	
	We claim that $|B_j|\le1$ for every $j$. Otherwise both
	unions $B_{j-1}\cup B_j$ and $B_j\cup B_{j+1}$ have
	size at least two. The corresponding labels $f_{j-1},f_j$
	are distinct, since $\ell=r\ge3$, and at most one equals
	$W$. The other has a nonempty core part, contradicting \eqref{eq17}.
	Every high vertex of $W$ consequently has degree exactly
	$r+1=k$ and belongs to every label of $P$.
	If all vertices of $W$ are high, every label equals $W$.
	Otherwise, at the unique low vertex $z\in W$, its two
	distinct incident labels in the cycle $P$ both contain
	$W\setminus\{z\}$ and $z$, so both equal $W$.
	Either conclusion contradicts simplicity. This completes the
	exclusion of dcc-pairs for all $3\le k\le r+1$.
	
	\medskip\noindent\emph{A disjoint path with an unused edge at an endpoint.}
	
	Let $(C,P)$ be an optimal dcp-pair, where
	\[
	P=u_1,f_1,u_2,\ldots,f_{\ell-1},u_\ell,
	\qquad 2\le\ell\le k-1\le r.
	\]
	Suppose that an endpoint belongs to an edge of
	$H'=H-E(C)-E(P)$. We derive a contradiction for the entire
	range $3\le k\le r+1$.
	
	An unused edge cannot contain both endpoints, since adding it to
	$P$ would improve (S4). By \cite[Claim 18]{KLMII}, every unused edge
	through an endpoint lies in $V(C)\cup W$, where $W=V(P)$.
	Put
	\[
	q=r-\ell+1\ge1,
	\qquad A_i=N_{H'}(u_i)\cap V(C)
	\quad(i\in\{1,\ell\}),
	\]
	and let $B_i$ be the set of labels of $C$ containing $u_i$.
	Whenever $A_i\ne\varnothing$, it is independent on $C$
	by \cite[Claim 16(b)]{KLMII}, and $|A_i|\ge q$.
	If $A_1\ne\varnothing$ and $B_\ell\ne\varnothing$,
	\cite[Claims 17(b) and 36]{KLMII} give
	\begin{equation}
		c\ge2q+2(\ell-1)+|B_\ell|=2r+|B_\ell|.
		\label{eq18}
	\end{equation}
	Since $c\le2k-1$ and $k\le r+1$, it follows that
	$|B_\ell|\le1$, also when $B_\ell=\varnothing$.
	
	\emph{Both endpoints have unused edges.}
	Distinct vertices in $A_1$ and $A_\ell$ have cyclic distance
	at least $\ell+1$, by \cite[Claim 17(c)]{KLMII}. The two unused labels
	used in this application are different, since neither contains
	both endpoints. We claim that
	\begin{equation}
		A_1=A_\ell=:A,\qquad |A|=q.
		\label{eq19}
	\end{equation}
	If neither set contains the other, the last line of
	\eqref{eq14}, with $d=\ell+1$, gives
	\[
	c\ge3q+2\ell-1\ge2r+2\ge2k,
	\]
	a contradiction. If the sets are nested but \eqref{eq19} fails, the first
	two lines, with the larger set playing $I$, instead give
	\[
	c\ge(\ell+1)(q+1)
	=2r+2+(\ell-1)(r-\ell)\ge2k,
	\]
	again a contradiction. This proves \eqref{eq19}, including $q=1$.
	
	Simplicity and uniformity now show that each endpoint has exactly
	one unused edge, namely
	\begin{equation}
		g_1=(W\setminus\{u_\ell\})\cup A,
		\qquad
		g_\ell=(W\setminus\{u_1\})\cup A.
		\label{eq20}
	\end{equation}
	At least one endpoint is high. Its degree is at least $k$,
	so it belongs to at least $k-\ell\ge1$ labels of $C$.
	Thus $B_1\cup B_\ell\ne\varnothing$. Every vertex of the
	common set $A$ is at distance at least $\ell$ from the
	defining endpoints of each label in this union: use the unused
	edge at the opposite endpoint in \cite[Claim 17(b)]{KLMII}.
	Claim 36 therefore gives
	\[
	c\ge2q+2(\ell-1)+|B_1\cup B_\ell|
	=2r+|B_1\cup B_\ell|.
	\]
	Consequently $k=r+1$ and $|B_1\cup B_\ell|=1$.
	
	Orient $P$ so that $x=u_1$ is high, and write
	$y=u_\ell$. By \eqref{eq20},
	\[
	r+1\le d_H(x)\le1+(\ell-1)+1=\ell+1\le r+1.
	\]
	Thus $\ell=r\ge3$, and $x$ belongs to every label of $P$.
	Replace its final label by $g_\ell$, and use the removed label
	to close the resulting path:
	\[
	x,f_1,u_2,\ldots,u_{\ell-1},g_\ell,y,f_{\ell-1},x.
	\]
	This is a Berge cycle with defining vertex set $W$, disjoint
	from $C$ in defining vertices and labels. It improves (S4),
	a contradiction.
	
	\emph{Only one endpoint has an unused edge.}
	Let the path be
	\[
	P=x,f_1,u_2,\ldots,f_{\ell-1},z,
	\]
	where $x$ has an unused edge. By \eqref{eq18}, the other endpoint
	has at most one label on $C$. If it were high, its degree
	would be at most $(\ell-1)+1\le k-1$, a contradiction.
	It is therefore the unique low vertex $z$.
	
	If $z$ belongs to a path label other than $f_{\ell-1}$,
	a P\'osa rotation fixes $x$ and exposes a high vertex at
	the other end. This preserves $W$, all path labels, and
	every optimization rule. By \eqref{eq18}, the new high endpoint must
	have an unused edge, reducing to the preceding case. Hence
	$d_P(z)=1$. Since $d_H(z)\ge2$, \eqref{eq18} forces
	\begin{equation}
		k=r+1,\qquad d_H(z)=2,\qquad B_z=\{e_0\}.
		\label{eq21}
	\end{equation}
	
	Let $A=N_{H'}(x)\cap V(C)$, and number the defining vertices
	of $C$ as $v_0,\ldots,v_{c-1}$, with $e_0$ joining
	$v_0$ and $v_1$. The set $A$ is independent, has size
	at least $q$, and lies at distance at least $\ell$ from
	both endpoints of $e_0$. Its allowed positions form the path
	\[
	v_{\ell+1},v_{\ell+2},\ldots,v_{c-\ell},
	\]
	on $c-2\ell\le2q-1$ vertices. Thus
	\begin{equation}
		c=2r+1,\qquad
		A=\{v_{\ell+1},v_{\ell+3},\ldots,v_{c-\ell}\},
		\qquad |A|=q.
		\label{eq22}
	\end{equation}
	Every unused edge through $x$ avoids $z$ and is contained
	in the $r$-set $(W\setminus\{z\})\cup A$. It is therefore
	unique. By \cite[Claim 17(a)]{KLMII}, any label of
	$B_x\setminus\{e_0\}$ has index between $\ell$ and
	$c-\ell$. Each such defining edge is incident with a vertex
	of the alternating set in \eqref{eq22}, and is excluded by Claim 16(a).
	Consequently $B_x\subseteq\{e_0\}$, and
	\[
	d_H(x)\le1+(\ell-1)+1\le r+1.
	\]
	Together with \eqref{eq21}, this gives
	\[
	d_H(x)+d_H(z)\le r+3<2r+1=2k-1,
	\]
	contrary to the all-pairs hypothesis. This excludes every dcp-pair
	having an endpoint in an unused edge.
	
	\medskip\noindent\emph{A disjoint path with no unused edge at either endpoint.}
	
	Suppose that a best pair is a dcp, that $2\le\ell\le k-1$, and that
	the case with an unused edge at an endpoint has already been excluded.
	Write
	\[
	P=u_1,f_1,u_2,\ldots,f_{\ell-1},u_\ell,\qquad W=V(P),
	\quad B_v=\{e\in E(C):v\in e\},\quad b_v=|B_v|.
	\]
	Thus $d_{H'}(u_1)=d_{H'}(u_\ell)=0$. Reordering this path while
	keeping its defining vertices and edge labels preserves all five
	optimization criteria. We use the cyclic-spacing estimates in
	\cite[Claims 34 and 37]{KLMII} and
	\[
	\ell(k-\ell+2)\ge2k\qquad(2\le\ell\le k-1).
	\]
	Indeed, $\ell(k-\ell+2)-2k=(\ell-2)(k-\ell)\ge0$.
	
	We use the following replacement observation. A path on $\ell$
	vertices using $E(P)$, with a new endpoint $y\notin V(C)\cup W$
	and all other vertices in $W$, forms a 2-good pair with $C$.
	If every vertex of
	$W$ has unused degree zero, \cite[Claim 18]{KLMII} forces every
	unused label at $y$ to have exactly $r-1$ core vertices.
	
	\emph{Both endpoints are high.}
	Let $t=k-\ell+1\ge2$. Each endpoint has at least $t$ incident
	cycle labels. For distinct labels in their two incidence sets, the
	cyclic distance is at least $\ell$.
	If these sets are different and not nested, Claim 34 gives
	$c\ge2t+2\ell-2=2k$. If they are properly nested, their total size
	is at least $2t+1$, giving the same contradiction. If they coincide
	and have at least $t+1$ labels, then $c\ge\ell(t+1)\ge2k$.
	Consequently
	\begin{equation}
		B_{u_1}=B_{u_\ell}=B,\qquad |B|=t,
		\qquad d_H(u_1)=d_H(u_\ell)=k,
		\label{eq23}
	\end{equation}
	and both endpoints lie in every path label. The degree-sum condition
	now forces $d_H(z)=k-1$.
	
	For each high vertex of $W$, rotate the path to make that vertex an endpoint
	while keeping a high vertex at the other end. Its unused degree is
	zero by the preceding endpoint case, so the argument for \eqref{eq23} applies
	again. Thus every high vertex of $W$ lies in all the $k$ labels
	of $E(P)\cup B$. If $z\in W$, choose a path label through $z$
	as the first label and arrange the other, high vertices arbitrarily;
	this exposes $z$, and again gives $d_{H'}(z)=0$.
	A label of $B_z\setminus B$ would have distance at least $\ell$
	from every label of $B$, forcing $c\ge\ell(t+1)\ge2k$.
	Hence $B_z\subseteq B$, and $z$, when present, misses exactly
	one of the $k$ labels in $E(P)\cup B$.
	
	Set
	\[
	J=\left(\bigcup_{f\in E(P)}f\right)\setminus(V(C)\cup W),
	\qquad U=W\cup J,
	\qquad I=\left(\bigcup_{f\in E(P)}f\right)\cap V(C).
	\]
	For $w\in J$, form a path $P_w$ with $\ell$ defining vertices
	and edge set $E(P)$, ending at $w$ and a high vertex: replace
	$z$ if $z\in W$, and otherwise replace any one vertex of $W$.
	All retained vertices lie in every path label, so a label through
	$w$ can be placed last. The pair $(C,P_w)$ is 2-good.
	
	By the replacement observation and Claim 17(b), an unused label
	through $w$ has $r-1$ core vertices at distance at least $\ell$
	from the defining endpoints of every label in $B$.
	Claim 37, with $q=q'=\ell$, would give
	\[
	c\ge(r-1)+\ell t+\ell>2k,
	\]
	a contradiction. Thus $d_{H'}(w)=0$. A cycle label outside $B$
	through $w$ similarly gives $c\ge\ell(t+1)\ge2k$.
	Every high vertex of $U$ therefore lies in all labels of
	$E(P)\cup B$, and $z$, if present, misses exactly one.
	Since $|B|\ge2$, some label of $B$ contains all of $U$ as well
	as its two defining cycle vertices. Hence $|U|\le r-2$, and
	$|I|\ge2$.
	
	Given $v\in I$, start with a path label containing $v$, then use
	$\ell-1$ high vertices of $W$ and all remaining path labels.
	This shows that $v$ has distance at least $\ell-1$ from the
	defining endpoints of every label in $B$. For $\ell\ge3$, \cite[Claim~37, with $q=\ell$ and $q'=\ell-1$]{KLMII} yields
	\[
	c\ge |I|+\ell t+2(\ell-1)-\ell
	\ge\ell(t+1)\ge2k.
	\]
	For $\ell=2$, the distance bound excludes every vertex of $I$ from the defining endpoint pairs of the labels
	in $B$. The pairs are disjoint because distinct labels of $B$ have cyclic distance at least two. Hence $c\ge
	|I|+2|B|\ge2+2t=2k$.
	Thus both endpoints cannot be high.
	
	\emph{A low endpoint.}
	Let the endpoints be $x\ne z$ and $z$, and put $a=d_H(z)$.
	If $z$ lies in two path labels, a rotation at a nonlast such label
	gives two high endpoints. Therefore
	\begin{equation}
		d_P(z)=1,\qquad b_z=a-1\ge1,\qquad b_x\ge2k-a-\ell.
		\label{eq24}
	\end{equation}
	If $B_x\ne B_z$, Claim 34 gives $c\ge2k+\ell-4$, excluding
	$\ell\ge4$. If $B_x=B_z$, then
	\[
	c\ge\ell b_z\ge\frac{\ell(2k-\ell-1)}2\ge2k
	\qquad(\ell\ge4),
	\]
	because the difference between the last expression and $2k$ is
	at least $(\ell+1)(\ell-4)/2$, using $k\ge\ell+1$.
	Only $\ell=2,3$ remain.
	
	\emph{Two defining vertices.}
	Let $P=x,f,z$, $A=B_z$, and $B=B_x$. Then
	$|B|>|A|\ge1$ and $|A|+|B|\ge2k-3$.
	No distinct labels in $A$ and $B$ are adjacent on $C$.
	Let $K=A\cap B$ and $J_0=E(C)\setminus(A\cup B)$.
	Each label of $K$ is an isolated component of $A\cup B$.
	The nonempty set $B\setminus A$ contributes another component,
	and $A\setminus B$, if nonempty, contributes one more. The
	separation condition also ensures $J_0\ne\varnothing$.
	Thus $J_0$ has at least $|K|+1$ cyclic components, and at least
	$|K|+2$ if $A\nsubseteq B$. The number of consecutive label
	pairs in $J_0$, equivalently cycle vertices incident with neither
	$A$ nor $B$, is consequently at most
	\begin{equation}
		c-|A|-|B|-1\le1,
		\label{eq25}
	\end{equation}
	and is zero if $A\nsubseteq B$.
	
	Every core vertex of $f$ is such a vertex by
	\cite[Claim 16(a)]{KLMII}. If $r\ge4$, $f$ therefore contains
	an outside vertex $w\notin\{x,z\}$. If $r=3$, a label of
	$A\cap B$ would contain $x,z$ and its two defining core
	vertices, so $A\cap B=\varnothing$; \eqref{eq25} is then zero and the
	same conclusion follows. The vertex $w$ is high.
	
	Apply the replacement observation to $x,f,w$ and $z,f,w$.
	An unused label through $w$ would have $r-1\ge2$ core vertices,
	all among the at most one vertex in \eqref{eq25}, by Claim 16(a).
	Hence $d_{H'}(w)=0$, and
	\[
	d_C(w)\ge d_H(w)-1\ge2k-a-2>a-1=d_C(z).
	\]
	Replacing $z$ by $w$ improves (S3), a contradiction.
	
	\emph{Three defining vertices.}
	Let $P=x,f_1,w,f_2,z$, where $z\notin f_1$, and put
	$A=B_z$, $b=|A|=a-1$.
	First suppose $a\le k-2$. Since $b_x\ge b+2$, Claim 34 forces
	\begin{equation}
		A\subsetneq B_x,\qquad c=2k-1,\qquad
		b_x+b=c-3,\qquad d_P(x)=2.
		\label{eq26}
	\end{equation}
	Indeed, nonnested sets give $c\ge2k$, while the nested-set
	estimate and \eqref{eq24} force all remaining inequalities to be equalities.
	Interchanging $x,w$ preserves the best pair, so the same
	conclusions apply to $B_w$, and $d_{H'}(w)=0$.
	
	Let $L_1,\ldots,L_b\ge3$ be the cyclic gaps between labels of
	$A$. Their open distance-two neighborhood has size
	\begin{equation}
		\sum_i\min\{L_i-1,4\}\ge\min\{c-b,2b+2\}.
		\label{eq27}
	\end{equation}
	To see the inequality, write $L_i=3+x_i$ and use
	$\sum_i\min\{x_i,2\}\ge\min\{\sum_i x_i,2\}$.
	This neighborhood avoids $B_x$, whose complement has size
	$b+3$ by \eqref{eq26}. Since $c-b\ge b+5$, \eqref{eq27} is impossible for
	$b\ge2$. Thus $b=1$ and $a=2$.
	
	Number the sole label of $A$ as $e_0$. The size and separation
	conditions give
	\begin{equation}
		B_x=B_w=E(C)\setminus\{e_{-2},e_{-1},e_1,e_2\}.
		\label{eq28}
	\end{equation}
	If instead $a=k-1$, Claim 34 and the same interchange of $x,w$ give
	\[
	B_x=B_w=A,\qquad |A|=k-2,\qquad d_H(x)=d_H(w)=k,
	\]
	with $x,w$ in both path labels and $d_{H'}(w)=0$.
	The labels of $A$ have mutual distance at least three.
	Every cyclic gap between them has length at most
	$c-3(|A|-1)\le8-k\le4$.
	
	In either case, put $D=B_x=B_w$. We have $A\subseteq D$,
	$d_P(x)=2$, and $d_{H'}(v)=0$ for every $v\in W$.
	At most three cycle vertices avoid incidence with $D$: \eqref{eq28}
	gives two, and the other case gives $c-2|A|\le3$.
	The gap descriptions place each within distance one of a defining
	endpoint of a label of $A$.
	A label of $A$ contains $x,w,z$ and its two defining cycle
	vertices, so $r\ge5$.
	By Claim 16(a), every core vertex of $f_1\cup f_2$ is among
	these at most three vertices. But for $v\in f_1\cap V(C)$, the
	path $v,f_1,w,f_2,z$, and for $v\in f_2\cap V(C)$, the path
	$v,f_2,w,f_1,x$, force distance at least two from the defining
	endpoints of every label of $A$. Hence both path labels avoid $V(C)$.
	
	Choose $y\in f_1\setminus\{x,w\}$. Then $y\ne z$, and
	$P_y=y,f_1,x,f_2,w$ is a disjoint path on three vertices.
	The replacement observation and Claim 16(a) exclude an unused
	label through $y$: its $r-1\ge4$ core vertices would avoid
	incidence with $D$.
	Consequently
	\[
	d_C(y)\ge d_H(y)-2\ge2k-a-3\ge a-1=d_C(z).
	\]
	Strict inequality improves (S3). Equality requires $a=k-1$,
	and then $d_H(y)\ge k$ forces $y\in f_1\cap f_2$.
	The replacement preserves (S1)--(S4). Originally just $f_2$
	contained all of $W$, whereas
	both labels contain $V(P_y)$. Thus (S5) increases from one to
	two, a contradiction.
	
	Every $2$-good dcp has fewer than $k$ defining vertices on its path, and a longest cycle with a disjoint path
	on at least two defining vertices exists. Thus in a best pair the second member has between $2$ and $k-1$
	defining vertices. Indeed, deleting one defining edge of the second cycle in a dcc gives a $2$-good dcp on the
	same defining vertices. We have excluded a dcc and both types of dcp. This proves $c(H)\ge\min\{2k,m\}$ when
	$3\le k\le r+1$.
	
	\section{Proof for \texorpdfstring{$k\ge r+2$}{k >= r+2}}\label{large:sec:large}
	
	To complete the proof of Theorem~\ref{thm1}, suppose $k\ge r+2$. Let
	\[
	B=\binom{k-1}{r-1},\qquad D=B+1,
	\]
	and suppose that $c=c(H)\le2k-1$.
	By \cite[Theorem 7]{KLMI}, $\delta(H)\le B$. Choose a
	minimum-degree vertex $z$. Since $d_H(z)\le B$, the degree-sum condition gives $d_H(v)\ge 2B+1-d_H(z)\ge D$ for $v\ne z$; call these vertices high, and denote $d_H(v)$ by $d(v)$ in this section.
	We also have $d(z)\ge2$, and
	\begin{equation}\label{eq29}
		d(v)=D\text{ for some }v\ne z
		\quad\Longrightarrow\quad d(z)=\delta(H)=B.
	\end{equation}
	
	Since $k\ge r+2$, we have $B\ge\binom{k-1}{2}\ge6$. Thus $m\ge D\ge7$ and $c\ge4$ by
	\cite[Proposition~8]{KLMI}. Let $C=v_1,e_1,\ldots,v_c,e_c,v_1$ be a longest cycle. As in
	Section~\ref{sec:small}, the incidence graph $I_H$ gives a lollipop with core $C$. We retain the
	indexing of \cite{KLMI}
	\[
	\begin{aligned}
		P&=u_1,f_1,u_2,\ldots,f_\ell,u_{\ell+1}
		&& (u_1=v_c,\text{ ordinary}),\\
		P&=f_1,u_2,\ldots,f_\ell,u_{\ell+1}
		&& (f_1=e_c,\text{ partial}).
	\end{aligned}
	\]
	Choose a best lollipop by applying the following criteria in order.
	\begin{enumerate}[label=(\alph*),itemsep=0pt,topsep=2pt]
		\item maximizing the cycle length;
		\item maximizing the tail length $\ell$;
		\item maximizing $\sum_{e\in E(C)}|e\cap W|$, where
		$W=V(P)\setminus V(C)$;
		\item preferring an ordinary lollipop.
	\end{enumerate}
	These are the first four criteria in \cite{KLMI}. With $C$ fixed, a change that preserves $W$, the path
	length, and the type of lollipop preserves optimality.
	A lollipop that meets the first two criteria is called good.
	In both types $|W|=\ell$. Put
	\[
	H'=H-E(C)-E(P),\qquad
	H''=H-E(C)-\{f_2,\ldots,f_\ell\}.
	\]
	For an ordinary tail $H''=H'+f_1$; for a partial tail $H''=H'$.
	Let $d_C(x)$ count the cycle labels containing $x$.
	
	We use \cite[Claims~3.1--3.5 and Lemma~8.1]{KLMI} under the criteria above. In particular, unused neighbors of the
	last vertex lie in $V(C)\cup W$;
	$N_{H''}(W)\cap V(C)$ is independent in the cyclic order.
	The two defining endpoints of every cycle edge meeting $W$ avoid this set.
	For the restrictions on connections at opposite endpoints, see \cite[Claims~3.3 and 3.5]{KLMI}. The endpoint
	degree estimates needed
	below are proved with the possible low vertex retained.
	
	\subsection{Bounds for a best lollipop}
	
	\begin{lemma}\label{lem2}
		The optimal tail length satisfies $\ell\ge2$.
	\end{lemma}
	\begin{proof}
		Suppose $\ell=1$. Relative to every longest cycle, every non-cycle
		label contains at most one outside vertex. Indeed, delete an edge node for an edge
		containing two outside vertices from the incidence graph, take a
		shortest connection from the cycle to either of them, and append
		that label and the other vertex. This gives a tail of length at
		least two. Call this consequence $(*)$.
		
		Since $n-c\ge2$, choose a high outside vertex $w$, and among
		longest cycles omitting $w$, maximize the number $b$ of cycle
		labels containing it. If $w$ has a non-cycle label, put
		$A=N_{H-E(C)}(w)$ and $a=|A|$. By $(*)$, $A\subseteq V(C)$.
		The insertion and label-exchange argument of
		\cite[Claim 3.2]{KLMI} uses precisely this local maximization:
		$A$ is independent on $C$, and no cycle label containing $w$
		touches $A$. Thus
		\[
		2a+b\le c,\qquad r-1\le a\le k-1,\qquad
		D\le d(w)\le\binom a{r-1}+c-2a\le D.
		\]
		The successive differences of $\binom a{r-1}-2a$ are nonnegative,
		and its last difference before $k-1$ is positive. Equality gives
		\[
		a=k-1,\qquad b=1,\qquad c=2k-1,
		\]
		and all $r$-sets containing $w$ and otherwise contained in $A$
		are non-cycle labels. Relabel so that
		\[
		A=\{v_2,v_4,\ldots,v_{2k-2}\},\qquad w\in e_c.
		\]
		At least $k-(r-1)\ge3$ odd-position vertices avoid $e_c$.
		Choose a high one, $p=v_{2i+1}$, necessarily with
		$1\le i\le k-2$. The cycle switches in
		\cite[proof of Lemma 4.1, Case 1.1]{KLMI} show that $p$ belongs
		to no cycle label except $e_{2i},e_{2i+1}$, and that every
		non-cycle label through $p$ has all its other core vertices in
		$A$. These restrictions use no degree assumption at another
		odd-position vertex.
		
		Each of the two neighbors of $p$ on $C$ is in $A$ and lies with $w$ in $\binom{k-2}{r-2}\ge3$ unused edges.
		Choose a different edge for each neighbor. Use these edges to replace $p$ by $w$, producing a longest cycle
		$C'$. The old non-cycle
		labels through $p$ remain unused, since none contains $w$.
		By $(*)$ for $C'$, they contain no old outside vertex.
		They are therefore contained in $A\cup\{p\}$, and there are at
		least $D-2=B-1$ of them. Consequently, for every $a_0\in A$,
		at least
		\[
		B-1-\binom{k-2}{r-1}=\binom{k-2}{r-2}-1\ge2
		\]
		of these labels contain $\{p,a_0\}$.
		The two removed labels omit $w$, since $w$ belongs only to $e_c$ among the edges of $C$. By $(*)$ applied to
		$C^\prime$, they contain no other old outside vertex either. If either contains an odd-position vertex $q\ne
		p$,
		choose a neighbor $a_0\in A$ of $q$ on $C'$.
		That removed label and an unused label through $\{p,a_0\}$
		insert $p$ between $q$ and $a_0$, giving a longer cycle.
		Hence these two labels are contained in $A\cup\{p\}$ as well.
		All labels through $p$ are now confined to this $k$-set,
		contradicting $d(p)\ge B+1$.
		
		It remains that all $w$-labels belong to $C$. If $d(w)\ge D+1$,
		then $d(w)\le2k-1$ forces $r=3,k=5$, since for $k\ge6$
		$\binom{k-1}{2}+2>2k-1$. Here at most one cycle label omits $w$.
		Let $T$ consist of the two endpoints of that edge, and let $T=\varnothing$ if there is no such edge. For
		another outside vertex $u$, every non-cycle $u$-label
		has its other two vertices in $T$: replacing any cycle vertex
		outside $T$ by $w$ would otherwise violate $(*)$.
		Every cycle $u$-label also omits $w$, by uniformity.
		Thus the only possible edge through $u$ is $\{u\}\cup T$, giving
		$d(u)\le1$, a contradiction.
		
		We may assume $d(w)=D$, so \eqref{eq29} gives
		$\delta(H)=B\ge k>r$. We use the expanding-set bound
		\cite[(8)--(9)]{KLMI}: if a $w$-expanding set $T\subseteq V(C)$
		has $q$ cyclic intervals, then
		\[
		b\le c-|T|+2-q.
		\]
		Two non-cycle labels through another outside vertex would have
		a core union of size at least $r$. If its size is $r$, it is
		independent, since distinct connecting labels would otherwise
		insert that vertex into $C$; the bound gives $b\le c-2r+2$.
		If its size is larger, it gives $b\le c-r$.
		Both contradict
		\[
		b=D\ge\binom{k-1}{2}+1>2k-4\ge c-r.
		\]
		Thus every other outside vertex has at most one non-cycle label.
		Since $rm\ge Bn>rn$, we have $m\ge n+1$. Writing $n=c+t$,
		at most $t-1$ non-cycle labels meet outside vertices, so at least
		two are contained in $V(C)$.
		
		If either is not a cyclic interval, the same bound gives
		$b\le c-r$. If both are intervals, equality at $b=c-r+1$
		would, by the equality clause of \cite[(9)]{KLMI}, make both their
		sets of internal cycle labels equal to $E(C)\setminus B_C$,
		where $B_C$ is the set of cycle labels containing $w$.
		The two intervals would then have the same vertex set, violating
		simplicity. Thus again $b\le c-r<D$, a contradiction.
	\end{proof}
	
	\begin{lemma}\label{lem3}
		There is an optimal lollipop whose last vertex is high.
	\end{lemma}
	\begin{proof}
		Suppose its last vertex is $z$. A non-cycle $z$-label other
		than $f_\ell$ permits a rotation if it is an earlier path label.
		If it is unused and meets $C$, reverse the tail from a core
		vertex in that label, obtaining an ordinary tail with a high
		last vertex. If it misses $C$, maximality confines it to $W$;
		as $r\ge3$, it contains a vertex other than $z$ and its
		predecessor, again permitting a rotation. These moves preserve
		$C,W$, length, and type unless they improve the type.
		
		It remains that $f_\ell$ is the sole non-cycle $z$-label.
		Since $d(z)\ge2$, some cycle label $e$ contains $z$.
		A partial tail can be reversed from $e$, preserving optimality.
		For an ordinary tail, set $x=u_2$ and consider the good partial
		tail
		\[
		e,z,f_\ell,u_\ell,\ldots,f_2,x.
		\]
		The unused hypergraph of the new tail is $H^{\prime\prime}$, so the original optimal tail supplies
		\cite[Claim 3.2]{KLMI}, and this good tail supplies
		\cite[Claim 3.3]{KLMI}. Also $z$ is isolated in $H^{\prime\prime}$.
		The original tail and $e$ give $c\ge2\ell+1$, hence
		$\ell\le k-1$.
		
		Relabel $e=e_c$. Put
		$A=N_{H^{\prime\prime}}(x)\cap V(C)$, let $b$ count the cycle labels
		through $x$, and set $b_0={\bf1}_{\{x\in e_c\}}$.
		Claim 3.3(2) puts $A$ in the interior of
		$v_\ell,\ldots,v_{c-\ell+1}$, and puts the other $b-b_0$
		labels on its edges. Claim 3.2 and the independent-set contraction
		bound \cite[Lemma 8.1]{KLMI} give, also trivially when $A=\varnothing$,
		\[
		|A|\le\left\lceil\frac{c-2\ell-(b-b_0)}2\right\rceil
		\le k-\ell-\left\lfloor\frac{b-b_0}2\right\rfloor.
		\]
		Because $z$ is isolated,
		$|N_{H^{\prime\prime}}(x)|\le|A|+\ell-2$.
		The original $f_1\in E(H^{\prime\prime})$ contains $x$, so this neighborhood
		has at least $r-1$ vertices. With
		$q=\lfloor(b-b_0)/2\rfloor$, decreasing the binomial upper
		index by one costs at least two throughout the relevant range.
		Consequently,
		\[
		d(x)\le\binom{k-2-q}{r-1}+\ell-1+b
		\le\binom{k-2}{r-1}+\ell+b_0.
		\]
		If $r\ge4$, then $\binom{k-2}{r-2}\ge k$, making this at
		most $B<D$. If $r=3$, then $e_c$ already contains two core
		vertices and $z$, so $b_0=0$. The bound is then at most $D$,
		with equality requiring $\ell=k-1$ and $d(x)=D$.
		By \eqref{eq29}, $d(z)=B$. However, Claim 3.3 for the original
		ordinary tail allows at most $c-2\ell\le1$ cycle label through
		$z$; together with its sole non-cycle label this gives
		$d(z)\le2<B$, a contradiction.
	\end{proof}
	
	\begin{lemma}\label{lem4}
		For an optimal tail with high last vertex $x=u_{\ell+1}$, put
		\[
		S_1=(N_{H'}(x)\cap V(P))\cup\{u_\ell\},\qquad
		S_2=\{u_i\in V(P):x\in f_i,\ u_i\notin S_1\}.
		\]
		Then $|S_1\cup S_2|\le k-1$ and $|S_1|\le k-2$.
	\end{lemma}
	\begin{proof}
		We adapt \cite[Lemma 5.8]{KLMI}. Its Part (A), the preliminary
		Claims 5.1--5.4, Corollaries 5.5--5.6, Claim 5.9, and the aligned-path
		construction use the structural properties above and 2-connectivity.
		They impose no degree condition at another vertex and do not use
		criterion (e). In Part (B), the estimates in Claims 5.11--5.12
		concern the fixed endpoint $x$. Thus only Claim 5.10, which changes
		the endpoint before using its degree, needs modification.
		
		In that claim, $|S_1|\ge k-1$ and $\ell\le k-1$ force
		an ordinary tail with $\ell=k-1$ and $S_1=V(P)\setminus\{x\}$.
		If $u_\ell\notin N_{H'}(x)$, the original structural counts give
		\[
		d(x)\le\binom{k-2}{r-1}+k\le B\quad(r\ge4).
		\]
		For $r=3$, each $f_i$ with $i\le\ell-2$ containing $x$
		is already contained in $N_{H'}[x]$; only
		$f_{\ell-1},f_\ell,e_{k-1}$ may add to that count. Hence
		$d(x)\le\binom{k-2}{2}+3\le B$, also a contradiction.
		Otherwise the same structural claims put every non-cycle label
		through $x$ in $T:=V(P)$, and allow only $e_{k-1}$ as a cycle
		label through $x$. Since $|T|=k$, equality is forced:
		$d(x)=D$, $x\in e_{k-1}$, and every $r$-subset of $T$
		containing $x$ is a non-cycle label.
		
		We now justify the endpoint change without losing $|S_1|\ge k-1$.
		For any high $y\in W\setminus\{x\}$, write
		$T\setminus\{x,y\}=\{a_1,\ldots,a_q\}$, where
		$a_1=u_1$ and $q=k-2\ge r$. With subscripts modulo $q$, use
		\[
		E_i=\{x,a_i,a_{i+1},\ldots,a_{i+r-2}\}\quad(1\le i\le q)
		\]
		for the prefix whose defining vertices are
		$a_1,a_2,\ldots,a_{q-1},x,a_q$, and append an $r$-set
		$F\subseteq T$ containing $\{x,a_q,y\}$.
		The cyclic windows $E_i$ are distinct because $r-1<q$, and
		all avoid $y$, whereas $F$ contains $y$. This is an optimal
		ordinary tail with the same $C,W$ and length.
		For $r\ge4$, each triple $\{x,y,w\}$, with
		$w\notin\{x,y\}$, lies in
		$\binom{k-3}{r-3}\ge3$ available labels, of which only $F$
		is used. Thus every vertex of $T\setminus\{y\}$ is still an
		unused neighbor of $y$. For $r=3$, only its predecessor
		$a_q$ may cease to be an unused neighbor, and the definition of
		$S_1$ adds it back. In either case $S_1=T\setminus\{y\}$.
		Repeating the preceding count for this high endpoint forces
		$y\in e_{k-1}$. Consequently $e_{k-1}$ contains all the at
		least $k-2$ high vertices of $W$, as well as its two defining
		core vertices, contrary to $|e_{k-1}|=r<k$.
		
		This proves $\ell\ge k$ in Claim 5.10. The remaining fixed-endpoint
		arguments of \cite[Lemma 5.8]{KLMI} now give the two asserted bounds.
	\end{proof}
	
	\begin{lemma}\label{lem5}
		Every optimal tail is ordinary, and $2\le\ell\le k-2$.
	\end{lemma}
	\begin{proof}
		\emph{A partial tail has length at least $k$.}
		Suppose instead that it has $2\le\ell\le k-1$, and choose a high
		last vertex $x$ by
		Lemma~\ref{lem3}. An unused core connection at $x$ would give an
		ordinary tail, so $N_{H'}(x)\subseteq W$. Also $x$ belongs to a
		cycle label, since otherwise
		\[
		d(x)\le\binom{\ell-1}{r-1}+\ell-1
		\le\binom{k-2}{r-1}+k-2\le B.
		\]
		
		We may choose both outside endpoints high. Indeed, if $u_2=z$,
		reverse from a cycle label through $x$. A non-cycle label through
		the new endpoint $z$, other than its last label, permits a rotation
		preserving the high first vertex, or gives an ordinary tail.
		It remains that that $f_2$ is the unique non-cycle label
		through $z$. In the original orientation, $z$ is then isolated in
		$H'$. Claim 3.3(2) gives
		\[
		d(x)\le F_r(\ell):=\binom{\ell-2}{r-1}
		+2k-\ell-\mathbf1_{\{r=3\}}.
		\]
		For $r=3$, the subtracted unit follows because the initial cycle
		triple contains its two core vertices and $z$, and so avoids $x$.
		By Pascal's identity, $F_r(\ell+1)-F_r(\ell)=\binom{\ell-2}{r-2}-1$ is nondecreasing. Hence $F_r$ is at most
		the larger of its two endpoint values. For $r\ge4$,
		\[
		F_r(2)=2k-2<D,\qquad
		D-F_r(k-1)=\binom{k-2}{r-2}+\binom{k-3}{r-2}-k\ge k-5>0.
		\]
		For $r=3$, the two differences are
		\[
		D-F_3(2)=\frac{(k-5)(k-2)}2,\qquad D-F_3(k-1)=k-4.
		\]
		Thus the only possible equality is $r=3,k=5,\ell=2,d(x)=7$.
		By \eqref{eq29}, $d(z)=6$. Equality requires $c=9$ and six
		cycle triples through $x$, none containing $z$; hence
		$d(z)\le3+1=4$, a contradiction.
		
		For either high endpoint, unused neighbors are in $W$, and reversal
		from an incident cycle label makes it the last vertex. The number of
		its incident labels in $C\cup P$ is at least
		\[
		D-\binom{k-2}{r-1}=\binom{k-2}{r-2}+1.
		\]
		This is at least $k+1$ for $r\ge4$, and at least $k-1$ for
		$r=3$. In the latter case equality would require $\ell=k-1$
		and every triple in $W$ through the endpoint to be unused.
		No incident label of $C\cup P$ could therefore lie in $W$.
		Only the last non-cycle path label could contain the endpoint:
		each earlier internal triple would lie in $W$.
		The initial cycle triple avoids it, and Claim 3.3(2) allows at most
		two other cycle labels. This gives at most three incident labels
		in $C\cup P$, contrary to $k-1\ge4$. Thus the bound is at least
		$k$ when $r=3$.
		
		Let $\mathcal B_1,\mathcal B_2$ be the two endpoint sets of incident
		cycle labels, and put $a=k-\ell$. Then
		\[
		|\mathcal B_i|\ge a+1,\qquad
		|\mathcal B_i|\ge a+2\quad\hbox{if }r\ge4.
		\]
		Claim 3.5 gives the transition counts used in
		\cite[Lemma 6.1]{KLMI}. For $r=3$ the sets are disjoint, and their
		two transitions give
		\[
		c\ge|\mathcal B_1|+|\mathcal B_2|+2(\ell-1)\ge2k.
		\]
		For $r\ge4$, disjoint sets give an even stronger inequality.
		If both differences are nonempty and $t=|\mathcal B_1\cap\mathcal B_2|$,
		then
		\[
		c\ge|\mathcal B_1\cup\mathcal B_2|+(t+2)(\ell-1)
		\ge2k+2+t(\ell-2)\ge2k.
		\]
		If one set properly contains the other, then
		$c\ge(a+3)\ell\ge2k$; if they are equal, then
		$c\ge(a+2)\ell\ge2k$. Every case contradicts $c<2k$.
		
		\emph{No tail has length at least $k-1$.}
		Choose a high last vertex $x$, and suppose $\ell\ge k-1$.
		If an unused label joins $x$ to a core vertex other than the
		ordinary entry vertex, the long core segment gives a longer cycle,
		as in the first case of \cite[Lemma 7.1]{KLMI}.
		Otherwise Lemma~\ref{lem4} gives at most $k-2$ unused neighbors
		and $k-1$ incident non-cycle path labels. Claim 3.3 and
		the partial-tail bound just proved give at most one incident cycle label. Thus
		\[
		d(x)\le\binom{k-2}{r-1}+k\le B\quad(r\ge4).
		\]
		For $r=3$, having at most $k-3$ unused neighbors similarly gives
		$d(x)\le\binom{k-3}{2}+k\le B$. Hence
		\[
		|N_{H'}(x)|=k-2,\qquad u_\ell\in N_{H'}(x).
		\]
		Let $F$ be the non-cycle path labels containing $x$, and let
		$b_x=d_C(x)$. Necessarily $|F|+b_x\ge k-1$.
		
		If $b_x=1$, \cite[Equation~(25)]{KLMI} forces an ordinary tail,
		$\ell=k-1$, and the unique cycle label $e_{k-1}$ through $x$.
		Rotating at $F\setminus\{f_\ell\}$ gives at least $k-3\ge2$
		distinct new endpoints. At least one is high; none belongs to the
		triple $e_{k-1}$, which already contains its two core vertices
		and $x$. Apply the same structural bounds to this rotated tail.
		We may therefore take a high endpoint with $b_x=0$.
		
		Now
		\[
		D\le d(x)\le\binom{k-2}{2}+|F|
		\le\binom{k-2}{2}+k-1=D.
		\]
		Writing $N=N_{H'}(x)$, equality gives $|F|=k-1$, every triple
		$\{x,p,q\}$ with $p,q\in N$ unused, and no label of $F$
		contained in $N\cup\{x\}$.
		Every vertex of $N$ belongs with $x$ to at least $k-3\ge2$
		unused triples. Choose such a triple $g$ through $u_\ell$
		avoiding the possible core entry vertex, and replace $f_\ell$
		by $g$. The resulting tail is still optimal.
		Let $f_\ell=\{u_\ell,x,w\}$; then $w\notin N\cup\{x\}$.
		Removing $g$ preserves every old unused neighbor of $x$, while
		releasing $f_\ell$ adds $w$.
		If $w\in V(C)\setminus V(P)$, use the first case above; if
		$w\notin V(C)\cup V(P)$, extend the new tail by $f_\ell,w$.
		Otherwise the new unused neighborhood in $V(P)$ has at least
		$k-1$ vertices, contrary to Lemma~\ref{lem4}.
		
		Thus $\ell\le k-2$. The partial-tail bound and Lemma~\ref{lem2}
		give the remaining assertions.
	\end{proof}
	
	\begin{lemma}\label{lem6}
		For an optimal ordinary tail with high last vertex $x=u_{\ell+1}$,
		put $y=u_2$, $A_v=N_{H''}(v)\cap V(C)$ for $v\in\{x,y\}$,
		and $b=d_C(x)$. Then
		\[
		A_y\subseteq A_x,\qquad N_{H'}[x]=A_x\cup W,\qquad
		|A_x|\le k-\ell-\lfloor b/2\rfloor.
		\]
		Moreover, $d_{H'}(x)>0$, $u_1\in N_{H'}(x)$,
		$A_x=N_{H'}(x)\cap V(C)$, and $A_y=A_x$ if $y$ is high.
		If $x\in f_1$, then $f_1\subseteq N_{H'}[x]$.
	\end{lemma}
	\begin{proof}
		First $c\ge2\ell+1$. Otherwise Claim 3.3 gives $b=0$ and
		$N_{H'}(x)\subseteq(W\setminus\{x\})\cup\{u_1\}$, whence
		\[
		d(x)\le\binom{\ell}{r-1}+\ell
		\le\binom{k-2}{r-1}+k-2\le B.
		\]
		The forbidden intervals in Claim 3.3 consequently give
		\begin{equation}\label{eq30}
			b\le c-2\ell.
		\end{equation}
		
		We also have $d_{H'}(x)>0$. Otherwise
		$D\le d(x)\le\ell+b\le c-\ell\le2k-3$, forcing
		\[
		r=3,\quad k=5,\quad\ell=2,\quad c=9,\quad d(x)=7.
		\]
		All inequalities are equalities: $x\in f_1\cap f_2$, and its
		cycle labels are $e_2,\ldots,e_6$, with entry $v_9$.
		By \eqref{eq29}, $\delta(H)=6$. Rotate to
		$v_9,f_1,x,f_2,y$. Claim 3.3 puts the cycle labels through $y$
		in the same interval, while Claim 3.5 excludes each of them
		because it is adjacent to a different label through $x$.
		Thus $d_C(y)=0$. The unused neighbors of $y$ lie in
		$\{v_3,v_4,v_5,v_6,v_9\}$, since $x$ is isolated in $H'$.
		They are independent by Claim 3.2, so there are at most three.
		Hence $d(y)\le\binom32+2=5$, a contradiction.
		
		Put
		\[
		T=N_{H'}(x)\cap V(C),\quad Q=N_{H'}(x),\quad q=|Q|,
		\quad F=\{f_i:x\in f_i\}.
		\]
		In particular $q\ge r-1$.
		By Claims 3.2--3.3, $T\setminus\{u_1\}$ is an independent
		subset of the internal vertices of the graph path
		$v_\ell,\ldots,v_{c-\ell}$, disjoint from the endpoints of
		the $b$ labels through $x$. Contracting those labels, or using
		\cite[Lemma 8.1]{KLMI}, gives
		\begin{equation}\label{eq31}
			|T\setminus\{u_1\}|
			\le\left\lceil\frac{c-2\ell-1-b}{2}\right\rceil
			\le k-\ell-1-\lfloor b/2\rfloor.
		\end{equation}
		This also holds when the set is empty, by \eqref{eq30}.
		
		If $u_1\notin T$, or some vertex of $W\setminus\{x\}$ is
		missing from $Q$, then $q\le k-2-\lfloor b/2\rfloor$.
		Successive decreases of the upper binomial index, down to $r-1$,
		cost at least two. Therefore
		\[
		D\le d(x)\le\binom q{r-1}+|F|+b
		\le\binom{k-2}{r-1}+|F|+1
		\le\binom{k-2}{r-1}+k-1.
		\]
		For $r\ge4$ the last expression is at most $B$. For $r=3$
		it equals $D$, so every such deficiency forces
		\begin{equation}\label{eq32}
			\begin{gathered}
				r=3,\quad\ell=k-2,\quad |F|=\ell,\quad d(x)=D,\\
				q=k-2-\lfloor b/2\rfloor,\qquad d_{H'}(x)=\binom q2.
			\end{gathered}
		\end{equation}
		Thus every path label contains $x$, and every triple
		$\{x,p,p'\}$ with $p,p'\in Q$ is unused.
		
		We first prove, for every optimal ordinary tail with high last
		vertex, that
		\begin{equation}\label{eq33}
			u_1\in N_{H'}(x).
		\end{equation}
		If not, equality in the preceding bounds forces
		$W\setminus\{x\}\subseteq Q$.
		Since $\ell=k-2\ge3$,
		$f_2=\{u_2,u_3,x\}$ would then be an unused triple,
		contrary to simplicity.
		Replacing the entry vertex by any $v\in f_1\cap V(C)$ preserves
		optimality and $H'$. Thus every such $v$ lies in $T$, proving
		\[
		A_x=T,\qquad |A_x|\le k-\ell-\lfloor b/2\rfloor.
		\]
		For $v\in A_y$, use an $H''$-label through $v,y$ as the first
		label of the tail. This preserves optimality and $H''$.
		Equation~\eqref{eq33} puts $v$ in its unused neighborhood of $x$,
		and hence in $A_x$. This proves $A_y\subseteq A_x$.
		If $y$ is high, reverse from an unused core connection through
		$x$, supplied by \eqref{eq33}. The new $H''$ is unchanged,
		and the reverse inclusion follows.
		
		Finally suppose $W\setminus\{x\}\nsubseteq Q$. Let $h\ge1$
		count its missing vertices. By \eqref{eq31},
		$q\le k-1-\lfloor b/2\rfloor-h$; comparison with
		\eqref{eq32} gives $h=1$.
		Since $f_1=\{u_1,y,x\}$ and $u_1\in Q$, the complete unused
		$x$-link forces $y\notin Q$. Thus $y$ is the unique missing
		vertex. If $\ell\ge4$, the label $f_3=\{u_3,u_4,x\}$ would
		also be unused. Hence $\ell=3,k=5$.
		Writing $w=u_3$, the labels are
		\[
		f_1=\{u_1,y,x\},\qquad f_2=\{y,w,x\},\qquad f_3=\{w,x,t\}.
		\]
		Simplicity gives $t\ne y$; the complete unused $x$-link gives
		$t\notin Q$. If $t\notin V(C)\cup W$, replace $f_3$ by an
		unused label through $w,x$ and append $f_3,t$, lengthening the
		tail. Otherwise $t\in V(C)\setminus Q$, and
		\[
		t,f_3,w,f_2,y,f_1,x
		\]
		is an optimal ordinary tail with the same labels and outside set.
		Applying \eqref{eq33} to it puts $t\in Q$, a contradiction.
		Thus $W\setminus\{x\}\subseteq Q$, and endpoint maximality now
		gives $N_{H'}[x]=A_x\cup W$.
		
		Finally, suppose $x\in f_1$, and put $U=A_x\cup W$.
		Every core vertex of $f_1$ lies in $A_x$, since $f_1\in E(H'')$.
		Thus a vertex $w\in f_1\setminus U$ would lie outside $V(C)\cup W$.
		An unused label $h$ through $x$ and a core vertex $v$ exists
		by \eqref{eq33}; then
		\[
		v,h,x,f_\ell,u_\ell,\ldots,f_2,u_2,f_1,w
		\]
		is a tail of length $\ell+1$, a contradiction.
	\end{proof}
	
	\subsection{Completion of the proof}
	
	\begin{lemma}\label{lem7}
		For an optimal tail with high last vertex $x$, some non-cycle
		label through $x$ has a vertex outside $N_{H'}[x]$.
	\end{lemma}
	\begin{proof}
		Suppose every such label is contained in
		$U:=N_{H'}[x]=A\cup W$, where $A=A_x$. Put
		$q=|U|-1$ and $b=d_C(x)$. Lemma~\ref{lem6} gives
		\[
		r-1\le q\le k-1-\lfloor b/2\rfloor,
		\qquad D\le d(x)\le\binom q{r-1}+b.
		\]
		Here $b=0$ is impossible. If $b\ge2$, put
		$t=\lfloor b/2\rfloor$. Decreasing the upper index in $B$
		first costs $\binom{k-2}{r-2}\ge3$, and each further decrease
		down to $r-1$ costs at least two. Thus
		\[
		\binom q{r-1}+b\le B-(2t+1)+b\le B<D.
		\]
		Consequently $b=1$, $q=k-1$, and $d(x)=D$.
		Every $r$-subset of $U$ containing $x$ is therefore a
		non-cycle label. In particular $a:=|A|=k-\ell\ge2$.
		Let $e$ be the unique cycle label through $x$.
		
		We construct an external $v,w$-path of length $\ell+1$ for
		any distinct $v,w\in A$. Write
		$W\setminus\{x\}=\{a_1,\ldots,a_{\ell-1}\}$, and consider the
		consecutive pairs in the cyclic ordering
		\[
		v,a_1,\ldots,a_{\ell-1},w,v.
		\]
		Choose distinct $(r-1)$-subsets of $U\setminus\{x\}$, one
		containing each pair. For $r=3$, take the pairs themselves. For $r\ge4$, each pair has $\binom{k-3}{r-3}\ge\binom{r-1}{2}\ge r-1$ candidates. Any candidate contains at most $r-1$ pairs of the cyclic order. For any collection $\mathcal{P}$ of pairs, count incidences between these pairs and their candidates. The count is at least $(r-1)|\mathcal{P}|$, and each candidate is counted at most $r-1$ times. Thus $\mathcal{P}$ has at least $|\mathcal{P}|$ candidates, and Hall's theorem gives the required choices. Adding $x$ to these sets gives distinct
		non-cycle labels $E_1,\ldots,E_{\ell+1}$, and
		\[
		R_{v,w}=v,E_1,a_1,\ldots,E_{\ell-1},a_{\ell-1},E_\ell,x,E_{\ell+1},w
		\]
		is the required path. Here the label for the pair
		$a_{\ell-1}w$ is used to reach $x$, and the label for $wv$
		is used last, so the internal defining vertices are exactly $W$.
		
		Number the vertices of $C-e$ by positions $0,\ldots,c-1$.
		For $v\in A$ at position $j$, the first $\ell$ edges of
		$R_{v,w}$, followed by $e$ and either return segment in $C-e$,
		give cycles of lengths $\ell+1+j$ and $\ell+c-j$.
		Thus $\ell\le j\le c-\ell-1$. Also, combining $R_{v,w}$
		with either $v,w$-segment of $C$ shows that both cyclic
		distances between $v,w$ are at least $\ell+1$.
		The $a-1$ successive gaps of $A$ in their common interval
		therefore satisfy
		\[
		(a-1)(\ell+1)\le c-2\ell-1\le2a-2,
		\]
		contrary to $a,\ell\ge2$.
	\end{proof}
	
	\begin{lemma}\label{lem8}
		We have $\ell\ge3$, and there is an optimal tail whose first
		outside vertex and last vertex are both high.
	\end{lemma}
	\begin{proof}
		First suppose $\ell=2$, and choose a high last vertex $x$.
		Let $P=u_1,f_1,y,f_2,x$ and
		$U=N_{H'}[x]=A_x\cup\{y,x\}$. Choose an unused label $g$
		through $\{x,y\}$, using Lemma~\ref{lem6}.
		If $w\in f_2\setminus U$ lies outside $C$, then
		$u_1,f_1,y,g,x,f_2,w$ is a longer tail. Otherwise
		$w\in V(C)\setminus A_x$, and $w,f_2,y,g,x$ is an optimal
		tail. Lemma~\ref{lem6} puts its entry $w$ in the unused
		neighborhood of $x$, which is contained in $N_{H''}(x)$, since
		\[
		H-E(C)-\{f_2,g\}\subseteq H-E(C)-\{f_2\}=H''.
		\]
		This contradicts $w\notin A_x$. Hence $f_2\subseteq U$.
		Lemma~\ref{lem6} also puts $f_1$ in $U$ when it contains
		$x$. All non-cycle labels through $x$ are now confined to
		$U$, contrary to Lemma~\ref{lem7}. Thus $\ell\ge3$.
		
		Choose a high last vertex $x$. Only $u_2=z$ remains to be
		considered. Take $g\in E(H')$ containing $\{x,z\}$.
		We claim that another label $h\in E(H'')\setminus\{g\}$
		contains $x$ and meets $C$. If not, Lemma~\ref{lem6}
		forces $g$ to be the unique such connection; in particular
		$x\notin f_1$, and all other unused labels through $x$
		are contained in $W$. Hence
		\[
		d(x)\le1+\binom{\ell-1}{r-1}+(\ell-1)+(c-2\ell)
		\le\binom{\ell-1}{r-1}+2k-1-\ell.
		\]
		The difference between consecutive values of the last expression is $\binom{\ell-1}{r-2}-1$, which is
		nondecreasing. Hence its maximum for $2\le\ell\le k-2$ is attained at an endpoint. The endpoint values are
		$2k-3$ and $\binom{k-3}{r-1}+k+1$.
		For $k\ge6$, their differences from $D$ are at least
		\[
		\frac{(k-5)(k-2)}2>0,
		\qquad
		\binom{k-2}{r-2}+\binom{k-3}{r-2}-k\ge k-5>0,
		\]
		a contradiction. If $r=3,k=5$, then $\ell=3$ and
		$W=\{z,u_3,x\}$. The unique connection is
		$g=\{x,z,v\}$, with $v\in V(C)$. An unused label through
		$x,u_3$ must therefore be $W$, so $x\notin f_2$ by
		simplicity. Only $f_3$ can contain $x$ among the path labels,
		giving $d(x)\le2+1+(c-2\ell)\le6<D=7$.
		This proves the claim.
		
		For $v\in h\cap V(C)$, the tail
		\[
		v,h,x,g,z,f_2,u_3,\ldots,f_{\ell-1},u_\ell
		\]
		has length $\ell$, the same outside set $W$, and distinct
		labels. Its first outside vertex $x$ and last vertex $u_\ell$
		are both high, as required.
	\end{proof}
	
	Take the tail supplied by Lemma~\ref{lem8}, and put
	$y=u_2$, $x=u_{\ell+1}$. Lemma~\ref{lem6} gives
	\[
	A_y=A_x=:A,\qquad U:=N_{H'}[x]=A\cup W.
	\]
	We show that every non-cycle label through $x$ is contained
	in $U$, contradicting Lemma~\ref{lem7}. This already
	holds for unused labels and, by Lemma~\ref{lem6}, for $f_1$
	if it contains $x$.
	
	Suppose $i\ge2$, $x\in f_i$, and $w\in f_i\setminus U$.
	Choose an unused label $g$ through $\{x,u_i\}$.
	Replacing the suffix at $u_i$ by
	$u_i,g,P[x,u_{i+1}]$ preserves optimality.
	If $w\notin V(C)$, appending the released label $f_i,w$
	gives a longer tail. Thus $w\in V(C)\setminus A$, and
	\[
	P_2=w,f_i,P[u_{i+1},x],g,P[u_i,y]
	\]
	is an optimal tail with outside set $W$ and high last vertex
	$y$. Its unused hypergraph is
	\[
	H'_2=H-E(C)-\{f_2,\ldots,f_\ell,g\}=H''-g.
	\]
	Lemma~\ref{lem6} puts its entry $w$ in
	$N_{H'_2}(y)\cap V(C)\subseteq A_y=A$, a contradiction.
	This proves $c(H)\ge2k$ when $k\ge r+2$.
	
	\section{Sharpness}\label{sec:sharp}
	
	The term $m$ is necessary in general. For $k\ge3$, put
	$r=k+1$ and $V=\mathbb Z_{2k+1}$. Take all cyclic intervals
	\[
	E_i=\{i,i+1,\ldots,i+k\}\pmod{2k+1},
	\]
	except $E_0$ and $E_k$. Since these two omitted intervals cover
	$V$ and intersect only in $k$, the resulting hypergraph has
	\[
	n=2k+1,\qquad m=2k-1,\qquad
	d_H(k)=k-1,\qquad d_H(v)=k\quad(v\ne k).
	\]
	In particular, $\sigma_2(H)=2k-1$, but $c(H)\le m<2k$.
	We verify $2$-connectivity of the incidence graph. Two of the given edges intersect since each has size $k+1$
	and $n=2k+1$. After deleting any edge node, all remaining edge nodes are therefore in the same component, and
	every vertex of $H$ still has positive degree since $k-1\ge2$.
	After deleting an original vertex $v$, choose a remaining edge
	not containing $v$, which exists since $d_H(v)\le k<2k-1$.
	It has $k+1$ vertices in a ground set of size $2k$, whereas
	every other remaining edge has at least $k$ vertices. Hence it meets every other edge. Every vertex other than the deleted one is still incident with an edge, so the incidence graph stays connected.
	
	For $k\ge r+1$, use the $2$-connected $r$-graph in \cite[Construction~1.2]{KLMI}. Its vertex set is the
	disjoint union of $X$ and $Y$, where $|X|=k-1$ and $|Y|=n-k+1$. Its edges are the $r$-subsets of $X\cup Y$
	that meet $Y$ in at most one vertex. With $B=\binom{k-1}{r-1}$,
	\[
	d(y)=B\quad(y\in Y),\qquad
	d(x)=B+(|Y|-1)\binom{k-2}{r-2}>B\quad(x\in X).
	\]
	Thus $\sigma_2(H)=2B$. No two defining vertices of $Y$ are
	consecutive on a Berge cycle, so $c(H)\le2k-2$, whereas
	\[
	m=\binom{k-1}{r}+|Y|B\ge (k+2)(k-1)>2k.
	\]
	This proves sharpness for every admissible $n$ when $k\ge r+1$.
	
	Let $k\ge3$ and $r\ge3k-6$. We construct a $2$-connected $r$-graph with $n=3r+1$, $m=3k-2$, $\delta(H)=k-1$,
	and $c(H)=2k-1$. Let $t=k-1$. Take disjoint $r$-sets $A_1,A_2,A_3$ and
	an additional vertex $x$. In $A_i$, mark
	\[
	M_i=\{a_{i,1},\ldots,a_{i,t-1}\},\qquad U_i=A_i\setminus M_i,
	\]
	and take the $t$ local edges
	\[
	g_i=A_i,\qquad e_{i,j}=(A_i\setminus\{a_{i,j}\})\cup\{x\}
	\quad(1\le j\le t-1).
	\]
	Add an $r$-set $F$ with
	\[
	M_1\cup M_2\cup M_3\subseteq F\subseteq A_1\cup A_2\cup A_3.
	\]
	This is possible because $3(t-1)\le r$.
	All labels are distinct. A marked vertex has degree $t$;
	an unmarked vertex has degree $t$ or $t+1$; and
	$d_H(x)=3(t-1)\ge t$. Since there are at least two marked vertices, $\delta(H)=t$ and $\sigma_2(H)=2t$. The construction has $3r+1$ vertices and $3t+1=3k-2$ edges.
	
	We verify 2-connectivity and the cycle length simultaneously.
	For $i=1,2,3$, choose $b_i\in U_i$ and define
	\[
	\begin{gathered}
		q_{i,0}=x,\quad q_{i,1}=b_i,\quad
		q_{i,j}=a_{i,j-1}\quad(2\le j\le t),\\
		h_{i,j}=e_{i,j}\quad(j<t),\qquad h_{i,t}=g_i.
	\end{gathered}
	\]
	Then
	\[
	Q_i=q_{i,0},h_{i,1},q_{i,1},\ldots,h_{i,t},q_{i,t}
	\]
	is a Berge path of length $t$, ending at a marked vertex of
	$F$. Indeed, $e_{i,j}$ omits only $a_{i,j}$, and contains
	both of its displayed consecutive vertices.
	
	In the incidence graph, append the node $F$ to each $Q_i$.
	The three resulting paths are internally disjoint $x,F$-paths,
	so their union is $2$-connected. Deleting a common end leaves three paths joined at the other end. Deleting an internal vertex leaves two paths joining both ends, and each remaining part of the third path still meets one end. This union contains
	every hyperedge node, all marked vertices, and one unmarked
	vertex from each branch. Every remaining original vertex is
	unmarked and has the $t\ge2$ local edge nodes as neighbors.
	Adding a vertex with at least two neighbors to a 2-connected graph
	preserves 2-connectivity; adding the remaining incidences does
	also. Hence $I_H$ is 2-connected.
	
	Deleting $x,F$ leaves three connected components, each with
	exactly $t$ hyperedge nodes. A simple cycle can meet at most
	two of these components, and therefore uses at most $2t+1$
	hyperedge nodes. Conversely, two of the displayed $x,F$-paths
	form a cycle with exactly $2t+1$ hyperedge nodes. Thus
	$c(H)=2t+1=2k-1$, as required.
	
	Since $r\ge3k-6\ge k$ and $k\ge3$, we have $n=3r+1>2k$ and $m=3k-2>2k$. Thus the degree-sum bound $2k-1$ is
	sharp at order $3r+1$. The same example has $\delta(H)=k-1$ and $c(H)=2k-1<\min\{2k,n,m\}$. This answers the
	question in \cite[Section~8]{KLMII} for $4\le k\le r$ with $r\ge3k-6$.

\end{document}